\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[a4paper,margin=22mm,headheight=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{enumerate}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{hyperref}

\definecolor{primary}{RGB}{20, 54, 93}
\definecolor{accent}{RGB}{166, 52, 41}
\definecolor{boxbg}{RGB}{243, 246, 250}

\hypersetup{
	colorlinks=true,
	linkcolor=primary,
	citecolor=primary,
	urlcolor=primary,
	pdftitle={Adaptive Nonparametric Estimation in Regime-Switching Regression Models under Weak Dependence},
	pdfsubject={Nonparametric Statistics, Goldenshluger-Lepski Method, Regime Switching, Weak Dependence}
}

\allowdisplaybreaks
\renewcommand{\headrulewidth}{0.4pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{primary!35}\leaders\hrule height \headrulewidth\hfill}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\argmin}{\operatorname*{arg\,min}}
\newcommand{\norm}[1]{\left\Vert #1 \right\Vert}
\newcommand{\abs}[1]{\left\vert #1 \right\vert}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}

\newcommand{\takeaway}[2]{%
	\vspace{6pt}\noindent\colorbox{boxbg}{%
		\parbox{\dimexpr\linewidth-2\fboxsep\relax}{%
			\vspace{4pt}\textbf{\color{primary}#1:}\hspace{0.5em}#2\vspace{4pt}%
		}%
	}\vspace{6pt}%
}

\definecolor{intuitionaccent}{RGB}{18, 107, 94}
\definecolor{intuitionbg}{RGB}{242, 248, 246}

\newcommand{\intuition}[2]{%
	\par\vspace{6pt}\noindent%
	\hbox to \linewidth{%
		{\color{intuitionaccent}\vrule width 3pt}%
		\colorbox{intuitionbg}{%
			\parbox{\dimexpr\linewidth-2\fboxsep-3pt\relax}{%
				\vspace{4pt}\textbf{\color{intuitionaccent}#1:}\hspace{0.5em}#2\vspace{4pt}%
			}%
		}%
	}\par\vspace{6pt}%
}

\title{\vspace{-1.2cm}\textbf{\Large\color{primary}Adaptive Nonparametric Estimation in Regime-Switching Regression Models under Weak Dependence}}
\author{José Hernández\\\small[\texttt{jose.salazar@udo.edu.ve}]}
\date{December 2026}

\begin{document}
	
	\maketitle
	\thispagestyle{plain}
	
	\begin{abstract}
		\noindent We study pointwise adaptive nonparametric estimation of the regression functions in a univariate regime-switching regression model under exponentially decaying $\alpha$-mixing weak dependence and Gaussian errors. Building on Padrino García's doctoral dissertation on adaptive regression estimation with unknown covariate density, we extend the Goldenshluger--Lepski bandwidth selection methodology to $K_0 \ge 2$ regimes across three complementary settings: (i) observable regimes with theoretical penalties, (ii) observable regimes with fully data-driven penalties based on empirical local variance estimators, and (iii) latent (\emph{Markov-switching}) regimes where state indicators are replaced by estimated weights. Writing each regime-specific regression function as the ratio $r_s(x)=m_s(x)/f_s(x)$ with a lower-truncated denominator, we establish all supporting technical bounds for the joint process $\mathbb{W}=((X_i,S_i))_{i\in\Z}$, pointwise oracle inequalities for the numerator, denominator, and ratio estimators, quadratic transfer inequalities (for both fixed and data-selected bandwidths), a Rao--Blackwell contraction for exact posterior weights, and uniform concentration of empirical variance estimators. We conclude that the resulting estimators achieve the quasi-minimax adaptive rate $(n/\log n)^{-\beta_s/(2\beta_s+1)}$, with $\beta_s=\beta_{1,s}\wedge\beta_{2,s}$, without prior knowledge of the Hölder regularities $\beta_{1,s}$ and $\beta_{2,s}$.
		
		\vspace{4pt}
	\end{abstract}
	
	\newpage
	
	\tableofcontents
	\vspace{8pt}
	
	%==============================================================================
	\section{Introduction}
	%==============================================================================
	
	Nonparametric estimation of the regression function $r(x) = \E[Y \mid X = x]$ is one of the central problems of modern mathematical statistics. From the classical Nadaraya--Watson kernel estimators \cite{Nadaraya1989} to asymptotic minimax theory over Hölder smoothness classes \cite{Stone1977,Ibragimov1979,Tsybakov2009}, it is well known that, in the non-adaptive setting, the optimal bandwidth $h_{\mathrm{opt}} \asymp n^{-1/(2\beta+1)}$ and the minimax rate $n^{-\beta/(2\beta+1)}$ depend critically on the unknown regularity $\beta > 0$ of the target function. In real-world applications, this regularity is never known in advance, which motivates the design of \emph{adaptive} procedures capable of selecting the smoothing parameter from the data and achieving optimal (or quasi-optimal, up to logarithmic factors) rates simultaneously over an entire scale of functional classes.
	
	A large portion of the literature on adaptive regression estimation has focused on the integrated $L_2$ risk \cite{Baraud2000,Baraud2001,Baraud2002,Massart2007}, both under independence and under temporal dependence. In contrast, studying the \emph{pointwise quadratic risk} $R(r,\hat{r},x) = \E[(\hat{r}(x)-r(x))^2]$ poses specific challenges, as it requires fine local control of both the bias and the stochastic deviations of the estimator. To address this problem, the bandwidth selection procedure proposed by Goldenshluger and Lepski \cite{Goldenshluger2011,Goldenshluger2013} has proven to be a highly versatile tool for deriving oracle inequalities and pointwise adaptivity in density, conditional density, and regression models \cite{Lepski2014,Nguyen2014,Bertin2014,Bertin2016}.
	
	When observations exhibit temporal dependence---a ubiquitous situation in economic, financial, and environmental time series---classical exponential inequalities for independent random variables no longer hold. The weak dependence framework introduced by Doukhan and Louhichi \cite{Doukhan1999} (and systematized in \cite{Dedecker2007,Bosq2012,Buhlmann2002}), together with the Bernstein inequality for sums of weakly dependent variables established by Doukhan and Neumann \cite{Doukhan2007}, made it possible to extend the Goldenshluger--Lepski method to pointwise adaptive estimation of the marginal density \cite{Bertin2017,Bertin2020a,Bertin2020b}. Building on this foundation, Padrino García \cite{PadrinoTesis} developed the theory of pointwise adaptive nonparametric estimation of the regression function under exponentially decaying $\alpha$-mixing weak dependence and Gaussian errors, addressing both the case of a known covariate density $g$ (generalizing \cite{Lepski2014}) and the case of an unknown density $g$ via a ratio estimator $\hat{r}_{h/h^*} = \hat{m}_h / \bar{g}_{h^*}$ with two separately selected bandwidths (in line with the decomposition in \cite{Fermin2017}).
	
	In the conclusions of his doctoral dissertation \cite[Ch.~5, p.~140]{PadrinoTesis}, Padrino García explicitly identified as a priority line of future research the extension of these adaptive methods to \emph{nonparametric regime-switching regression models under weak dependence}. Regime-switching (or \emph{Markov-switching}) models describe phenomena whose structural dynamics alternate among $K_0 \ge 2$ discrete states governed by a stochastic process $\mathbb{S} = (S_i)_{i\in\Z}$, and have been studied in the non-adaptive setting for nonlinear autoregressive processes by Fermín, Ríos, and Rodríguez \cite{Fermin2017}. However, transferring oracle theory and pointwise adaptivity to this context raises substantive technical challenges:
	\begin{enumerate}[(a)]
		\item Both the conditional densities and the regression functions depend on the state $s \in \{1,\dots,K_0\}$, so the entire probabilistic machinery (variance, product covariances, and Bernstein's inequality) must be reformulated over the joint bivariate process $\mathbb{W} = ((X_i,S_i))_{i\in\Z}$ and over the subdensities $f_s(x) = \pi_s g_s(x)$.
		\item In the latent-regime setting, the indicator $\1_{\{S_i=s\}}$ is unobservable and must be replaced by estimated weights $\hat{w}_{i,s}$ computed from the full sample $\cD_n = \{(X_i,Y_i)\}_{i=1}^n$. This destroys the term-by-term stationary $\alpha$-mixing structure and precludes a direct application of the Bernstein inequality from \cite{Doukhan2007}.
		\item The theoretical penalties inherited from Chapter~4 of \cite{PadrinoTesis} depend on unknown population constants ($r_{\sup,s}, \sigma_s, \pi_s, g_{\sup,s}$); hence, achieving a fully implementable procedure requires constructing empirical (\emph{data-driven}) penalties and proving their uniform concentration under unbounded Gaussian errors.
	\end{enumerate}
	
	The present paper resolves the proposed problem comprehensively and rigorously, providing all complete proofs. In particular, we introduce three key methodological contributions: (i) a continuous-interval formulation of the ratio-estimator transfer inequality that resolves a domain imprecision when evaluating at non-adaptive optimal bandwidths; (ii) a bridge strategy based on the \emph{Rao--Blackwell contraction} with exact posterior weights $w_{i,s} = \Prob(S_i = s \mid \cD_n)$, which avoids imposing restrictive exponential-forgetting assumptions on the hidden filter; and (iii) a covariance interpolation technique with weights $(3/4, 1/4)$ over the squared kernel $\widetilde{K}=K^2$ to establish the uniform concentration of the empirical local variance estimators in the \emph{data-driven} version.
	
	The remainder of the paper is organized as follows. Section~\ref{sec:planteamiento} formulates the statistical model, hypotheses $(H_1)$--$(H_6)$, the estimators, and the theoretical goals. Section~\ref{sec:tecnicos} proves the supporting technical lemmas and propositions for the joint process $\mathbb{W}$. Section~\ref{sec:observable} establishes the oracle inequalities for the numerator, denominator, and ratio in the observable-regime setting, together with consistency and the non-adaptive convergence rate. Section~\ref{sec:latente} extends these results to the latent-regime (\emph{Markov-switching}) setting. Section~\ref{sec:datadriven} develops and proves the theoretical validity of the fully data-driven penalty. Section~\ref{sec:adaptatividad} proves the unified theorem on pointwise quasi-minimax adaptivity. Finally, Section~\ref{sec:conclusiones} presents the conclusions and directions for future research.
	
	%==============================================================================
	\section{Problem Formulation and Estimation Strategy}
	\label{sec:planteamiento}
	%==============================================================================
	
	\subsection{Statistical model}
	
	Let $(\Omega, \mathcal{A}, \Prob)$ be a probability space, and consider a sample of size $n \ge 2$ generated by the univariate regime-switching regression model:
	\begin{equation}
		Y_i = r_{S_i}(X_i) + \epsilon_i, \qquad i = 1, \dots, n,
		\label{eq:modelo}
	\end{equation}
	where:
	\begin{itemize}
		\item $X_i \in \R$ is the explanatory variable (covariate) and $Y_i \in \R$ is the response variable.
		\item $\mathbb{S} = (S_i)_{i \in \Z}$ is a regime process taking values in a finite state space $\cE = \{1, \dots, K_0\}$ (with $K_0 \ge 2$ known). Typically, $\mathbb{S}$ is a homogeneous, irreducible, and aperiodic Markov chain with stationary distribution $\pi = (\pi_1, \dots, \pi_{K_0})$ such that $\pi_s = \Prob(S_i = s) > 0$ for every $s \in \cE$.
		\item For each regime $s \in \cE$, $r_s : \R \to \R$ is an unknown regression function defined by
		\[
		r_s(x) = \E[Y_i \mid X_i = x, S_i = s].
		\]
		\item To guarantee exact conditional independence between the noise and the joint process $\mathbb{W} = ((X_i, S_i))_{i \in \Z}$ when the variance depends on the regime, the errors are represented as
		\[
		\epsilon_i = \sigma_{S_i}\xi_i, \qquad (\xi_i)_{i=1}^n \stackrel{\text{i.i.d.}}{\sim} \mathcal{N}(0, 1),
		\]
		with $\sigma_s > 0$ for all $s \in \cE$, where $(\xi_i)_{i=1}^n$ is independent of $\mathbb{W}$. Thus, $\epsilon_i \mid S_i = s \sim \mathcal{N}(0, \sigma_s^2)$.
	\end{itemize}
	
	Depending on the observability of the regime process $\mathbb{S}$, we distinguish two settings:
	\begin{enumerate}[1.]
		\item \textbf{Observable regime:} The full sample $\{(X_i, Y_i, S_i)\}_{i=1}^n$ is observed.
		\item \textbf{Latent regime (\emph{Markov-switching}):} Only $\cD_n = \{(X_i, Y_i)\}_{i=1}^n$ is observed, while $(S_i)_{i=1}^n$ remains hidden.
	\end{enumerate}
	
	\subsection{Model assumptions and preliminaries}
	
	Fix a point $x \in \R$ and the shrinking neighborhood
	\[
	B(x) = \left[x - \frac{2}{(\log n)^2},\; x + \frac{2}{(\log n)^2}\right].
	\]
	Let $g_s$ denote the conditional density of $X_i$ given $S_i = s$, and let $f_s(u) = \pi_s g_s(u)$ be the joint subdensity associated with regime $s \in \cE$. We introduce the constants $f_{\inf, s} = \pi_s g_{\inf, s}$, $f_{\sup, s} = \pi_s g_{\sup, s}$, $g_{\sup} = \sum_{s' \in \cE} f_{\sup, s'}$, $r_{\sup} = \max_{s' \in \cE} r_{\sup, s'}$, and $\sigma_{\max} = \max_{s' \in \cE} \sigma_{s'}$. Extending assumptions $(H_1)$--$(H_5)$ of \cite[Chs.~3 and 4]{PadrinoTesis} to each regime $s \in \cE$, we assume:
	
	\begin{itemize}
		\item[\textbf{$(H_1)$}] \textbf{Bounded conditional densities:} For each $s \in \cE$, there exist constants $0 < g_{\inf, s} \le g_{\sup, s} < \infty$ such that
		\[
		g_{\inf, s} \le g_s(u) \le g_{\sup, s}, \qquad \forall u \in B(x).
		\]
		In particular, $0 < f_{\inf, s} \le f_s(u) \le f_{\sup, s} < \infty$ for all $u \in B(x)$.
		\item[\textbf{$(H_2)$}] \textbf{Bounded bivariate joint densities:} There exists $Q > 0$ such that for every pair of indices $(i, j)$ with $i \neq j$ and every $(s, s') \in \cE^2$, the joint density $g_{i,j}^{(s,s')}$ of $(X_i, X_j)$ given $(S_i = s, S_j = s')$ satisfies
		\[
		\abs{g_{i,j}^{(s,s')}(u, v)} \le Q, \qquad \forall u, v \in B(x).
		\]
		\item[\textbf{$(H_3)$}] \textbf{Weak dependence of the joint process:} For $u, v \in \N$, tuples $i_{1:u} = (i_1,\dots,i_u) \in \Z^u$ and $j_{1:v} = (j_1,\dots,j_v) \in \Z^v$ with gap $q(i_{1:u}, j_{1:v}) = \min(j_{1:v}) - \max(i_{1:u}) \ge k$, and bounded measurable functions $G_u : (\R\times\cE)^u \to \R$, $G_v : (\R\times\cE)^v \to \R$, define the $\alpha$-mixing correlation coefficient of $\mathbb{W} = ((X_i,S_i))_{i\in\Z}$ as
		\[
		\alpha_k(\mathbb{W}) = \sup_{u,v\in\N} \sup_{q(i_{1:u},j_{1:v})\ge k} \sup_{G_u, G_v} \frac{\abs{\Cov(G_u(W_{i_{1:u}}), G_v(W_{j_{1:v}}))}}{4\norm{G_u}_\infty\norm{G_v}_\infty}.
		\]
		We assume that $\mathbb{W}$ is stationary and that there exists $a \in (0, 1)$ such that
		\[
		\alpha_k(\mathbb{W}) \le a^k, \qquad \forall k \in \N.
		\]
		\item[\textbf{$(H_4)$}] \textbf{Boundedness of the regression functions:} For each $s \in \cE$, there exists $r_{\sup, s} > 0$ such that $\abs{r_s(u)} \le r_{\sup, s}$ for all $u \in B(x)$.
		\item[\textbf{$(H_5)$}] \textbf{Kernel properties:} $K : \R \to \R$ is a kernel of order $m_0 \in \N$ with compact support contained in $[-1, 1]$ and $\norm{K}_\infty < \infty$ (which implies $\norm{K}_1 < \infty$, $\norm{K}_2 < \infty$, and $\norm{K}_4 < \infty$).
	\end{itemize}
	
	In the latent-regime setting, fixing a label permutation for identifiability, let $w_{i,s} = \Prob(S_i = s \mid \cD_n)$ denote the exact posterior weights and $\hat{w}_{i,s} \in [0, 1]$ estimated weights computed from $\cD_n$, with error $\delta_{i,s} = \hat{w}_{i,s} - w_{i,s}$. We add the following condition:
	\begin{itemize}
		\item[\textbf{$(H_6)$}] \textbf{Uniform consistency of the estimated weights:} There exist a deterministic sequence $\varepsilon_n \in (0, 1]$ with $\varepsilon_n \to 0$ and a constant $C_w > 0$ such that the event $\cG_n = \{\max_{1 \le i \le n} \abs{\hat{w}_{i,s} - w_{i,s}} \le \varepsilon_n\}$ satisfies
		\[
		\Prob(\cG_n^c) \le C_w n^{-12}.
		\]
	\end{itemize}
	
	We recall the standard definitions of Hölder regularity and kernel order \cite{Tsybakov2009,PadrinoTesis}, as well as the Bernstein inequality for weakly dependent processes that serves as the probabilistic cornerstone of our proofs.
	
	\begin{definition}[Hölder class]
		Let $\beta > 0$ and $L > 0$. The Hölder class $\Sigma(\beta, L)$ is the set of all functions $f : \R \to \R$ such that the derivative $f^{(l)}$ of order $l = \lfloor \beta \rfloor = \max\{k \in \N \cup \{0\} : k < \beta\}$ exists and satisfies
		\[
		\abs{f^{(l)}(u) - f^{(l)}(v)} \le L \abs{u - v}^{\beta - l}, \qquad \forall u, v \in \R.
		\]
	\end{definition}
	
	\begin{definition}[Kernel of order $m_0$]
		Let $m_0 \in \N$. A function $K : \R \to \R$ is said to be a kernel of order $m_0$ if the functions $u \mapsto u^j K(u)$ are integrable for $j = 0, 1, \dots, m_0$ and satisfy
		\[
		\int_{\R} K(u)\,du = 1, \qquad \int_{\R} u^j K(u)\,du = 0, \quad j = 1, \dots, m_0.
		\]
	\end{definition}
	
	\begin{proposition}[Bernstein inequality under weak dependence; Doukhan and Neumann \cite{Doukhan2007}]
		\label{prop:DN}
		Let $Z_1, \dots, Z_n$ be centered real-valued random variables with $S_n = \sum_{i=1}^n Z_i$ and $\sigma_n^2 = \Var(S_n)$. Set $\psi(u, v) = uv$ and suppose there exist positive constants $K_0, M_0, L_1, L_2$, $\mu \ge 0$, $\nu \ge 0$, and a non-increasing sequence $(\rho(k))_{k \ge 0}$ such that, for every $u$-tuple $(i_1,\dots,i_u)$ and $v$-tuple $(j_1,\dots,j_v)$ with $1 \le i_1 \le \dots \le i_u < i_u + k \le j_1 \le \dots \le j_v \le n$:
		\begin{enumerate}[(i)]
			\item $\abs{\Cov(Z_{i_1}\cdots Z_{i_u}, Z_{j_1}\cdots Z_{j_v})} \le K_0^2 M_0^{u+v-2} ((u+v)!)^{\nu} \psi(u,v) \rho(j_1 - i_u)$;
			\item $\sum_{k=0}^\infty (k+1)^r \rho(k) \le L_1 L_2^r (r!)^{\mu}$ for all $r \ge 0$;
			\item $\E\abs{Z_i}^r \le (r!)^{\nu} M_0^r$ for all $r \ge 0$.
		\end{enumerate}
		Then, for all $t \ge 0$,
		\[
		\Prob(S_n \ge t) \le \exp\!\left( -\frac{t^2/2}{\cA_n + (\cB_n^*)^{1/(\mu+\nu+2)} t^{(2\mu+2\nu+3)/(\mu+\nu+2)}} \right),
		\]
		where $\cA_n \ge \sigma_n^2$ and $\cB_n^* = 2 L_2 \max(K_0, M_0) \max\!\left\{1,\; \frac{2^{4+\mu+\nu} n K_0^2 L_1}{\cA_n}\right\}$.
	\end{proposition}
	
	\subsection{Objective, estimators, and Goldenshluger--Lepski procedures}
	
	The performance criterion is the pointwise mean squared error for each regime $s \in \cE$:
	\[
	R(r_s, \hat{r}_s, x) = \E\!\left[\big(\hat{r}_s(x) - r_s(x)\big)^2\right] = \norm{\hat{r}_s(x) - r_s(x)}_{L_2}^2.
	\]
	We assume that $m_s(\cdot) = r_s(\cdot) f_s(\cdot) \in \Sigma(\beta_{1,s}, L_{1,s})$ and $f_s(\cdot) = \pi_s g_s(\cdot) \in \Sigma(\beta_{2,s}, L_{2,s})$, with \textbf{unknown} regularities $\beta_{1,s}, \beta_{2,s} \in (0, m_0]$. Since $r_s(x) = m_s(x)/f_s(x)$ and denoting $K_h(z) = h^{-1}K(z/h)$, in the \textbf{observable-regime setting} we define for bandwidths $h > 0$ and $h^* > 0$:
	\begin{equation}
		\hat{m}_{s, h}^{\mathrm{obs}}(x) = \frac{1}{n}\sum_{i=1}^{n} K_h(x - X_i) Y_i \1_{\{S_i = s\}}, \qquad
		\hat{f}_{s, h^*}^{\mathrm{obs}}(x) = \frac{1}{n}\sum_{i=1}^{n} K_{h^*}(x - X_i) \1_{\{S_i = s\}},
		\label{eq:est_obs}
	\end{equation}
	and the ratio estimator with lower-truncated denominator:
	\begin{equation}
		\hat{r}_{s, h/h^*}^{\mathrm{obs}}(x) = \frac{\hat{m}_{s, h}^{\mathrm{obs}}(x)}{\bar{f}_{s, h^*}^{\mathrm{obs}}(x)}, \qquad
		\bar{f}_{s, h^*}^{\mathrm{obs}}(x) = \max\!\left\{\hat{f}_{s, h^*}^{\mathrm{obs}}(x),\; \frac{1}{\log n}\right\}.
		\label{eq:est_cociente}
	\end{equation}
	(In Sections~\ref{sec:tecnicos} and \ref{sec:observable}, which treat the observable regime, we omit the superscript $\mathrm{obs}$ whenever no ambiguity arises.)
	
	\intuition{A safety floor to prevent \textit{"explosions"}}{Before diving into the technical bounds for the ratio estimator, it is helpful to visualize the underlying practical issue: when the subdensity $f_s(x)$ approaches zero in some region, dividing directly by its estimator $\hat{f}_{s,h^*}(x)$ can cause the error to blow up uncontrollably. Lower truncation at $(\log n)^{-1}$ acts as a \textbf{safety floor} that prevents the ratio from exploding, keeping the denominator stable without introducing asymptotic bias in regions where $f_s(x)$ is strictly positive.}
	
	For adaptive bandwidth selection, we consider the geometric grids
	\begin{align}
		\cH &= \{e^{-i}\}_{i=0}^M \cap [h_{\min}, h_{\max}], & h_{\min} &= \frac{(\log n)^8}{n}, & h_{\max} &= \frac{1}{(\log n)^2}, & M &= \left\lfloor \log\!\left(\frac{n}{(\log n)^8}\right)\right\rfloor, \label{eq:mallaH} \\
		\cH^* &= \{2^{-k} : k \in \N\} \cap [h_{\min}^*, h_{\max}^*], & h_{\min}^* &= \frac{e^{\sqrt{\log n}-1}}{n}, & h_{\max}^* &= e^{-\sqrt{\log n}}. \label{eq:mallaHstar}
	\end{align}
	
	\paragraph{1. GL procedure with theoretical penalty.}
	For $h, h' \in \cH$ and $h^*, h' \in \cH^*$, we introduce the oversmoothed auxiliary estimators
	\[
	\hat{m}_{s, h, h'}(x) = \frac{1}{n}\sum_{i=1}^n (K_h * K_{h'})(x - X_i) Y_i \1_{\{S_i = s\}}, \qquad
	\hat{f}_{s, h^*, h'}(x) = \frac{1}{n}\sum_{i=1}^n (K_{h^*} * K_{h'})(x - X_i) \1_{\{S_i = s\}},
	\]
	where $*$ denotes convolution. The adaptive bandwidths $\hat{h}_s \in \cH$ and $\hat{h}_s^* \in \cH^*$ are chosen via
	\begin{equation}
		\hat{h}_s = \argmin_{h \in \cH} \{A_s(h, x) + V_s(h)\}, \qquad
		\hat{h}_s^* = \argmin_{h^* \in \cH^*} \{A_s^*(h^*, x) + V_s^*(h^*)\},
		\label{eq:GL_teorico}
	\end{equation}
	where $\{z\}_+ = \max(z, 0)$,
	\begin{align*}
		A_s(h, x) &= \max_{h' \in \cH} \Big\{\abs{\hat{m}_{s, h, h'}(x) - \hat{m}_{s, h'}(x)} - V_s(h')\Big\}_+, \\
		A_s^*(h^*, x) &= \max_{h' \in \cH^*} \Big\{\abs{\hat{f}_{s, h^*, h'}(x) - \hat{f}_{s, h'}(x)} - V_s^*(h')\Big\}_+,
	\end{align*}
	and the penalties are defined, with $\gamma > 2$, $\gamma^* > 2$, $\delta_n = (\log n)^{-1/5}$, $\delta_n^* = (\log n)^{-1/2}$, $A_{1,s} = (r_{\sup,s}^2 + \sigma_s^2)f_{\sup,s}\norm{K}_2^2$, and $A_{1,s}^* = f_{\sup,s}\norm{K}_2^2$, by
	\begin{equation}
		V_s(h) = \sqrt{2\gamma A_{1,s}}(\norm{K}_1 + 1)(1 + \delta_n)\frac{(\log n)^{1/2}}{(nh)^{1/2}}, \qquad
		V_s^*(h^*) = \sqrt{2\gamma^* A_{1,s}^*}(\norm{K}_1 + 1)(1 + \delta_n^*)\frac{(\log n)^{1/2}}{(nh^*)^{1/2}}.
		\label{eq:penalizaciones}
	\end{equation}
	
	\intuition{The automatic balance between bias and variance}{The Goldenshluger--Lepski procedure in \eqref{eq:GL_teorico} can be understood as a \textbf{two-pan balance} that locally trades off bias and variance without prior knowledge of the regularities $\beta_{1,s}$ and $\beta_{2,s}$: the \textbf{contrast term} ($A_s(h,x)$ or $A_s^*(h^*,x)$) detects when a bandwidth is too wide (high bias because it flattens genuine features of the curve), whereas the \textbf{penalty} ($V_s(h)$ or $V_s^*(h^*)$) reins in bandwidths that are too narrow (high variance because they track data noise too closely).}
	
	\paragraph{2. GL procedure in the latent-regime setting.}
	Replacing $\1_{\{S_i=s\}}$ by $\hat{w}_{i,s}$ in \eqref{eq:est_obs}--\eqref{eq:est_cociente} yields $\hat{m}_{s, h}^{\mathrm{lat}}(x)$, $\hat{f}_{s, h^*}^{\mathrm{lat}}(x)$, and $\hat{r}_{s, h/h^*}^{\mathrm{lat}}(x)$, selecting $\hat{h}_s^{\mathrm{lat}} \in \cH$ and $\hat{h}_s^{*,\mathrm{lat}} \in \cH^*$ using the same grids $\cH, \cH^*$ and penalties $V_s, V_s^*$ (or their \emph{data-driven} versions).
	
	\paragraph{3. Fully data-driven GL procedure.}
	In Section~\ref{sec:datadriven}, the unknown constants in \eqref{eq:penalizaciones} are replaced by empirical local variance estimators $\widehat{J}_s(h)$ and $\widehat{J}_s^*(h^*)$ together with the maximum-bandwidth comparison rule $h \vee h' = \max\{h, h'\}$.
	
	\begin{table}[!htbp]
		\centering
		\caption{Summary of the analyzed settings, selection rules, and established theoretical results.}
		\label{tab:resumen_escenarios}
		\begin{tabularx}{\linewidth}{l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X}
			\toprule
			\textbf{Setting} & \textbf{Estimator / GL Rule} & \textbf{Key Tool} & \textbf{Main Results} \\
			\midrule
			Observable (theoretical) & $\hat{r}_{s,\hat{h}_s/\hat{h}_s^*}^{\mathrm{obs}}$ with $K_h*K_{h'}$ and $V_s, V_s^*$ & Truncation $M_{n,s}$, Bernstein \cite{Doukhan2007}, and $(2/3,1/3)$ interpolation & Theorems~\ref{thm:oraculo_m}, \ref{thm:oraculo_cociente}, \ref{thm:vel_noadapt}, and \ref{thm:adaptatividad}(i) \\
			\addlinespace
			Latent regime & $\hat{r}_{s,\hat{h}_s^{\mathrm{lat}}/\hat{h}_s^{*,\mathrm{lat}}}^{\mathrm{lat}}$ with weights $\hat{w}_{i,s}$ under $(H_6)$ & Rao--Blackwell contraction with $w_{i,s}$ and uniform control of $\mathcal{E}_{s,h}$ & Lemmas~\ref{lem:rao_blackwell}--\ref{lem:perturbacion}, Theorems~\ref{thm:oraculo_latente} and \ref{thm:adaptatividad}(iii) \\
			\addlinespace
			Data-driven & $\hat{r}_{s,\widehat{h}_s^{\mathrm{dd}}/\widehat{h}_s^{*,\mathrm{dd}}}$ with $\widehat{J}_s, \widehat{J}_s^*$ and $h \vee h'$ & Kernel $\widetilde{K}=K^2$, $(3/4,1/4)$ interpolation, and uniform concentration & Lemma~\ref{lem:conc_J}, Theorem~\ref{thm:oraculo_dd}, Corollary~\ref{cor:oraculo_cociente_dd}, and Theorem~\ref{thm:adaptatividad}(ii) \\
			\bottomrule
		\end{tabularx}
	\end{table}
	
	The \textbf{three theoretical goals} of the problem, summarized in Table~\ref{tab:resumen_escenarios}, consist of proving for each regime $s \in \cE$: (1) pointwise oracle inequalities for the numerator, denominator, and ratio across all three settings; (2) mean-squared control of the ratio estimator (transfer inequality, consistency, and non-adaptive rate); and (3) pointwise quasi-minimax adaptivity at the rate $(n/\log n)^{-\beta_s/(2\beta_s+1)}$ with $\beta_s = \beta_{1,s} \wedge \beta_{2,s}$.
	
	%==============================================================================
	\section{Preliminary Technical Results under Weak Dependence}
	\label{sec:tecnicos}
	%==============================================================================
	
	In this section we fix an observable regime $s \in \cE$ and establish all supporting technical lemmas and propositions for the joint process $\mathbb{W} = ((X_i, S_i))_{i\in\Z}$. We introduce the truncation threshold
	\[
	M_{n,s} = \sigma_s \log n + r_{\sup, s}.
	\]
	
	\begin{proposition}[Bias bounds on Hölder classes]
		\label{prop:sesgo}
		Under $(H_1)$ and $(H_5)$:
		\begin{enumerate}[(i)]
			\item If $m_s \in \Sigma(\beta_{1,s}, L_{1,s})$ with $0 < \beta_{1,s} \le m_0$ and $L_{1,s} > 0$, then for every $h > 0$,
			\[
			\abs{\E[\hat{m}_{s, h}(x)] - m_s(x)} = \abs{(K_h * m_s)(x) - m_s(x)} \le A_{0,s} h^{\beta_{1,s}},
			\]
			where $A_{0,s} = \frac{L_{1,s}}{l_{1,s}!}\int_{\R} \abs{u}^{\beta_{1,s}}\abs{K(u)}\,du$ and $l_{1,s} = \lfloor \beta_{1,s} \rfloor$.
			\item If $f_s \in \Sigma(\beta_{2,s}, L_{2,s})$ with $0 < \beta_{2,s} \le m_0$ and $L_{2,s} > 0$, then for every $h^* > 0$,
			\[
			\abs{\E[\hat{f}_{s, h^*}(x)] - f_s(x)} = \abs{(K_{h^*} * f_s)(x) - f_s(x)} \le A_{0,s}^* (h^*)^{\beta_{2,s}},
			\]
			where $A_{0,s}^* = \frac{L_{2,s}}{l_{2,s}!}\int_{\R} \abs{u}^{\beta_{2,s}}\abs{K(u)}\,du$ and $l_{2,s} = \lfloor \beta_{2,s} \rfloor$.
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		For (i), using the stationarity of $\mathbb{W}$, the independence of $\xi_i$ from $\mathbb{W}$, and $\E[\xi_i]=0$:
		\[
		\E[\hat{m}_{s, h}(x)] = \E\big[K_h(x - X_1)(r_s(X_1) + \sigma_s\xi_1)\1_{\{S_1 = s\}}\big] = \int_{\R} K_h(x - t) r_s(t)\pi_s g_s(t)\,dt = (K_h * m_s)(x).
		\]
		With the change of variable $u = (x - t)/h$ and using $\int_{\R} K(u)\,du = 1$, we obtain
		\[
		\E[\hat{m}_{s, h}(x)] - m_s(x) = \int_{\R} \big(m_s(x - hu) - m_s(x)\big) K(u)\,du.
		\]
		Applying the Taylor--Lagrange formula of order $l_{1,s} = \lfloor \beta_{1,s} \rfloor \le m_0$ to $m_s(x - hu)$ around $x$, there exists $\zeta_u \in [0, 1]$ such that
		\[
		m_s(x - hu) = m_s(x) + \sum_{j=1}^{l_{1,s}-1} \frac{(-hu)^j}{j!} m_s^{(j)}(x) + \frac{(-hu)^{l_{1,s}}}{l_{1,s}!} m_s^{(l_{1,s})}(x - \zeta_u hu).
		\]
		Since $K$ is a kernel of order $m_0 \ge l_{1,s}$, the moments $\int_{\R} u^j K(u)\,du$ vanish for $1 \le j \le l_{1,s}$. Subtracting the zero term $\int_{\R}\frac{(-hu)^{l_{1,s}}}{l_{1,s}!} m_s^{(l_{1,s})}(x) K(u)\,du$ and using $m_s \in \Sigma(\beta_{1,s}, L_{1,s})$ along with $\zeta_u^{\beta_{1,s}-l_{1,s}} \le 1$:
		\begin{align*}
			\abs{\E[\hat{m}_{s, h}(x)] - m_s(x)}
			&= \frac{h^{l_{1,s}}}{l_{1,s}!} \abs{\int_{\R} \big(m_s^{(l_{1,s})}(x - \zeta_u hu) - m_s^{(l_{1,s})}(x)\big) u^{l_{1,s}} K(u)\,du} \\
			&\le \frac{h^{\beta_{1,s}} L_{1,s}}{l_{1,s}!} \int_{\R} \abs{u}^{\beta_{1,s}} \zeta_u^{\beta_{1,s}-l_{1,s}} \abs{K(u)}\,du \le A_{0,s} h^{\beta_{1,s}}.
		\end{align*}
		Because $\operatorname{supp}(K) \subseteq [-1, 1]$ and $\norm{K}_\infty < \infty$, the integral $\int_{\R}\abs{u}^{\beta_{1,s}}\abs{K(u)}\,du$ is finite. The proof of (ii) is identical, using $\E[\hat{f}_{s, h^*}(x)] = \int_{\R} K_{h^*}(x - t)f_s(t)\,dt = (K_{h^*} * f_s)(x)$.
	\end{proof}
	
	\begin{lemma}[Elementary moment bounds]
		\label{lem:momentos_elem}
		Under $(H_1)$, $(H_2)$, $(H_4)$, and $(H_5)$, for every $h \in (0, h_{\max})$ and all indices $i \neq j$:
		\begin{enumerate}[(i)]
			\item $\E\big[(K_h(x - X_i)\sigma_s \xi_i \1_{\{S_i = s\}})^2\big] \le \frac{B_{1,s}}{h}$, with $B_{1,s} = \sigma_s^2 f_{\sup, s} \norm{K}_2^2$;
			\item $\E\big[(K_h(x - X_i) r_s(X_i) \1_{\{S_i = s\}})^2\big] \le \frac{B_{2,s}}{h}$, with $B_{2,s} = r_{\sup, s}^2 f_{\sup, s} \norm{K}_2^2$;
			\item $\E\big[\abs{K_h(x - X_i)\1_{\{S_i = s\}} K_h(x - X_j)\1_{\{S_j = s\}}}\big] \le Q\norm{K}_1^2$;
			\item $\E\big[\abs{K_h(x - X_i) r_s(X_i)\1_{\{S_i = s\}}}\big] \le r_{\sup, s} f_{\sup, s} \norm{K}_1$.
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		Since $h < h_{\max} = (\log n)^{-2}$ and $\operatorname{supp}(K) \subseteq [-1, 1]$, every point $t$ where $K_h(x - t) \neq 0$ satisfies $t \in [x - h, x + h] \subset B(x)$.
		For (i), by independence of $\xi_i$ and $\mathbb{W}$, $\E[\xi_i^2] = 1$, $(H_1)$, and the change of variable $u = (x - t)/h$:
		\[
		\E\big[(K_h(x - X_i)\sigma_s \xi_i \1_{\{S_i = s\}})^2\big] = \sigma_s^2 \int_{B(x)} K_h^2(x - t) f_s(t)\,dt \le \frac{\sigma_s^2 f_{\sup, s}}{h} \int_{\R} K^2(u)\,du = \frac{B_{1,s}}{h}.
		\]
		For (ii), applying $(H_4)$ ($\abs{r_s(t)} \le r_{\sup, s}$ on $B(x)$) and the same change of variable yields the bound $B_{2,s}/h$. For (iii), since $\Prob(S_i = s, S_j = s) \le 1$, by $(H_2)$ the joint subdensity of $(X_i, X_j)$ on $\{S_i = s, S_j = s\}$ is bounded by $Q$ on $B(x)^2$, whence
		\[
		\E\big[\abs{K_h(x - X_i)\1_{\{S_i = s\}} K_h(x - X_j)\1_{\{S_j = s\}}}\big] \le Q \iint_{\R^2} \abs{K_h(x - t)}\abs{K_h(x - w)}\,dt\,dw = Q\norm{K}_1^2.
		\]
		Finally, for (iv), using $(H_1)$ and $(H_4)$ gives
		\[
		\E\big[\abs{K_h(x - X_i)r_s(X_i)\1_{\{S_i = s\}}}\big] \le r_{\sup, s} f_{\sup, s} \int_{\R}\abs{K_h(x - t)}\,dt = r_{\sup, s} f_{\sup, s}\norm{K}_1. \qedhere
		\]
	\end{proof}
	
	\begin{proposition}[Variance of $\hat{m}_{s, h}$]
		\label{prop:varianza_m}
		Under $(H_1)$--$(H_5)$, for every $h \in (0, h_{\max})$ and all $n \ge 3$:
		\[
		\Var\big(\hat{m}_{s, h}(x)\big) = \E\!\left[\big(\hat{m}_{s, h}(x) - \E[\hat{m}_{s, h}(x)]\big)^2\right] \le \frac{A_{1,s}}{nh} + A_{2,s}\frac{(\log n)^{-1/2}}{nh},
		\]
		where $A_{1,s} = B_{1,s} + B_{2,s}$, $A_{2,s} = \frac{2A_{3,s}}{\abs{\log a}} + 12A_{4,s}$, $A_{3,s} = r_{\sup,s}^2\norm{K}_1^2(Q + f_{\sup,s}^2)$, and $A_{4,s} = \frac{4}{1 - a} r_{\sup,s}^2 \norm{K}_\infty^2$.
	\end{proposition}
	
	\begin{proof}
		Let $h \in (0, h_{\max})$ and $n \ge 3$ be arbitrary. Substituting $Y_i \1_{\{S_i = s\}} = r_s(X_i)\1_{\{S_i = s\}} + \sigma_s \xi_i \1_{\{S_i = s\}}$ and setting $\tilde{W}_{i,s} = K_h(x - X_i) r_s(X_i)\1_{\{S_i = s\}}$, we decompose
		\[
		\Var\big(\hat{m}_{s, h}(x)\big) = I_1 + I_2 + I_3,
		\]
		where $I_1 = \Var\!\left(\frac{1}{n}\sum_{i=1}^n \tilde{W}_{i,s}\right)$, $I_2$ is the cross term between signal and noise, and
		\[
		I_3 = \frac{1}{n^2}\E\!\left[\left(\sum_{i=1}^n K_h(x - X_i)\sigma_s\xi_i\1_{\{S_i = s\}}\right)^2\right].
		\]
		By the independence of $(\xi_i)_{i=1}^n$ and $\mathbb{W}$ together with $\E[\xi_i] = 0$, we have $I_2 = 0$ and the cross terms in $I_3$ vanish, so Lemma~\ref{lem:momentos_elem}(i) yields $I_3 \le B_{1,s}/(nh)$.
		
		For $I_1$, we write $I_1 \le I_4 + I_5$, where $I_4 = \frac{1}{n^2}\sum_{i=1}^n \Var(\tilde{W}_{i,s}) \le B_{2,s}/(nh)$ by Lemma~\ref{lem:momentos_elem}(ii), and we split the covariances at a cutoff lag $u_n \ge 0$:
		\[
		I_5 = \frac{2}{n^2}\sum_{i=1}^{n-1}\left(\sum_{k=1}^{u_n}\abs{\Cov(\tilde{W}_{i,s}, \tilde{W}_{i+k,s})} + \sum_{k=u_n+1}^{n-i}\abs{\Cov(\tilde{W}_{i,s}, \tilde{W}_{i+k,s})}\right).
		\]
		For $1 \le k \le u_n$, by Lemma~\ref{lem:momentos_elem}(iii)--(iv),
		\[
		\abs{\Cov(\tilde{W}_{i,s}, \tilde{W}_{i+k,s})} \le \E\abs{\tilde{W}_{i,s}\tilde{W}_{i+k,s}} + (\E\abs{\tilde{W}_{i,s}})^2 \le r_{\sup,s}^2\norm{K}_1^2(Q + f_{\sup,s}^2) = A_{3,s}.
		\]
		For $k > u_n$, since $\tilde{W}_{i,s}$ is a bounded function of $W_i = (X_i, S_i)$ with $\abs{\tilde{W}_{i,s}} \le r_{\sup,s}\norm{K}_\infty / h$, assumption $(H_3)$ yields $\abs{\Cov(\tilde{W}_{i,s}, \tilde{W}_{i+k,s})} \le 4 r_{\sup,s}^2 \norm{K}_\infty^2 h^{-2} a^k$. Summing the geometric series gives
		\[
		\sum_{k=u_n+1}^{n-i}\abs{\Cov(\tilde{W}_{i,s}, \tilde{W}_{i+k,s})} \le \frac{4r_{\sup,s}^2\norm{K}_\infty^2}{1 - a}\frac{a^{u_n+1}}{h^2} = A_{4,s}\frac{a^{u_n+1}}{h^2}.
		\]
		Choosing $u_n = \left\lfloor \frac{1}{h\abs{\log a}(\log n)^{1/2}}\right\rfloor$, we have $u_n \le \frac{1}{h\abs{\log a}(\log n)^{1/2}} < u_n + 1$, and since $a \in (0, 1)$,
		\[
		I_5 \le \frac{1}{nh}\left(\frac{2A_{3,s}}{\abs{\log a}(\log n)^{1/2}} + 2A_{4,s}\frac{1}{h}\exp\!\left(-\frac{1}{h(\log n)^{1/2}}\right)\right).
		\]
		Setting $y = (h(\log n)^{1/2})^{-1} > (\log n)^{3/2}$ (since $h < (\log n)^{-2}$) and using $e^y > y^3/6$ for $y > 0$, we obtain for $n \ge 3$ ($\log n > 1$):
		\[
		\frac{1}{h}e^{-\frac{1}{h(\log n)^{1/2}}} = (\log n)^{1/2} y e^{-y} < \frac{6(\log n)^{1/2}}{y^2} < \frac{6}{(\log n)^{5/2}} \le \frac{6}{(\log n)^{1/2}}.
		\]
		Adding the bounds for $I_3$, $I_4$, and $I_5$ completes the proof.
	\end{proof}
	
	To apply Proposition~\ref{prop:DN} to the truncated estimator, we define for $h \in \cH$:
	\[
	G_s(W_i, \xi_i) = \frac{1}{n}\big(r_s(X_i) + \sigma_s\xi_i\big) K_h(x - X_i)\1_{\{S_i = s\}}\1_{\{\abs{r_s(X_i)+\sigma_s\xi_i} \le M_{n,s}\}},
	\]
	$Z_{i,s} = G_s(W_i, \xi_i) - \E[G_s(W_i, \xi_i)]$, and $G_{s, u}(W_{i_{1:u}}, \xi_{i_{1:u}}) = \prod_{r=1}^u Z_{i_r, s}$.
	
	\begin{lemma}[Bounds for the truncated process]
		\label{lem:truncado_elem}
		Under $(H_1)$, $(H_2)$, $(H_4)$, and $(H_5)$, for every $i \in \N$ and $k \ge 1$:
		\begin{enumerate}[(i)]
			\item $\E[\abs{G_s(W_i, \xi_i)}] \le \frac{B_{3,s}}{n}$, with $B_{3,s} = \left(r_{\sup,s} + \sigma_s\sqrt{\frac{2}{\pi}}\right) f_{\sup,s} \norm{K}_1$;
			\item $\E[\abs{G_s(W_i, \xi_i) G_s(W_{i+k}, \xi_{i+k})}] \le \frac{B_{4,s}}{n^2}$, with $B_{4,s} = \left(r_{\sup,s} + \sigma_s\sqrt{\frac{2}{\pi}}\right)^2 Q\norm{K}_1^2$;
			\item $\abs{\Cov(G_s(W_i, \xi_i), G_s(W_{i+k}, \xi_{i+k}))} \le \frac{B_{5,s}}{n^2}$, with $B_{5,s} = B_{4,s} + B_{3,s}^2$;
			\item $\abs{G_s(W_i, \xi_i)} \le \frac{B_{6,s}}{2}\frac{M_{n,s}}{nh}$ and $\abs{Z_{i,s}} \le B_{6,s}\frac{M_{n,s}}{nh}$, with $B_{6,s} = 2\norm{K}_\infty$.
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		Since $\1_{\{\abs{r_s(X_i)+\sigma_s\xi_i} \le M_{n,s}\}} \le 1$, $\E[\abs{\xi_i}] = \sqrt{2/\pi}$, and $(\xi_i, \xi_{i+k})$ is independent of $\mathbb{W}$, (i) and (ii) follow from the triangle inequality and Lemma~\ref{lem:momentos_elem}(iii)--(iv). Part (iii) is immediate from $\abs{\Cov(U,V)} \le \E\abs{UV} + \E\abs{U}\E\abs{V}$. Part (iv) follows from $\abs{K_h(\cdot)} \le \norm{K}_\infty / h$ and the truncation indicator, whence $\abs{Z_{i,s}} \le 2\norm{G_s}_\infty \le 2\norm{K}_\infty M_{n,s}/(nh)$.
	\end{proof}
	
	\intuition{The balance behind the $(2/3, 1/3)$ weights}{The bounds that follow concentrate exponents, subordinate constants, and the lag split around the threshold $u_n = \lfloor (h\abs{\log a}(\log n)^{1/2})^{-1}\rfloor$. Conceptually, interpolating the two complementary bounds with weights $(2/3, 1/3)$ seeks to \textbf{balance two opposing effects}: compensating for the loss of independence at short lags against the exponential decay of $\alpha$-mixing dependence at long lags, keeping probability tails under control even when the Gaussian noise is unbounded (relying on the truncation $M_{n,s} = \sigma_s\log n + r_{\sup,s}$).}
	
	\begin{proposition}[Product covariances for $Z_{i,s}$]
		\label{prop:cov_productos}
		Let $u, v, k \in \N$ and $(i_1,\dots,i_u, j_1,\dots,j_v) \in \N^{u+v}$ be such that $i_1 \le \dots \le i_u < i_u + k \le j_1 \le \dots \le j_v$. Under $(H_1)$--$(H_5)$, for every $h \in \cH$ and $n \ge 3$:
		\[
		\gamma_{s, h}(u, v) := \abs{\Cov\big(G_{s, u}(W_{i_{1:u}}, \xi_{i_{1:u}}),\; G_{s, v}(W_{j_{1:v}}, \xi_{j_{1:v}})\big)} \le uv\,(D_{1,s}(h))^{u+v-2} D_{2,s}(h)\, a^{k/3},
		\]
		where $D_{1,s}(h) = \frac{B_{6,s} M_{n,s}}{nh}$, $D_{2,s}(h) = \frac{B_{7,s}}{n^2 h}$, and $B_{7,s} = \big(14 B_{5,s} B_{6,s}(\sigma_s + r_{\sup,s})\big)^{2/3}$.
	\end{proposition}
	
	\begin{proof}
		Let $l = u + v \ge 2$. We derive two complementary bounds for $\gamma_{s, h}(u, v)$ and interpolate them.
		
		\emph{Direct bound.} Write $\gamma_{s, h}(u, v) \le \Gamma_1 + \Gamma_2$, with
		\[
		\Gamma_1 = \abs{\E\!\left[\prod_{r=1}^u Z_{i_r, s}\prod_{m=1}^v Z_{j_m, s}\right]}, \qquad
		\Gamma_2 = \abs{\E\!\left[\prod_{r=1}^u Z_{i_r, s}\right]}\abs{\E\!\left[\prod_{m=1}^v Z_{j_m, s}\right]}.
		\]
		In $\Gamma_1$, since $i_u < j_1$ ($i_u \neq j_1$), we bound the remaining $l - 2$ factors by $D_{1,s}(h)$ (Lemma~\ref{lem:truncado_elem}(iv)) and retain $Z_{i_u, s} Z_{j_1, s}$. Expanding $\abs{Z_{i,s}} \le \abs{G_s(W_i,\xi_i)} + \E\abs{G_s}$ and applying Lemma~\ref{lem:truncado_elem}(i)--(ii):
		\[
		\Gamma_1 \le (D_{1,s}(h))^{l-2}\E\big[\abs{Z_{i_u, s} Z_{j_1, s}}\big] \le (D_{1,s}(h))^{l-2}\frac{B_{4,s} + 3B_{3,s}^2}{n^2}.
		\]
		In $\Gamma_2$, bounding $u - 1$ factors in the first block and $v - 1$ in the second by $D_{1,s}(h)$ (noting that $\Gamma_2 = 0$ if $u = 1$ or $v = 1$), we obtain $\Gamma_2 \le (D_{1,s}(h))^{l-2} \E\abs{Z_{i_1, s}}\E\abs{Z_{j_1, s}} \le (D_{1,s}(h))^{l-2} \frac{4B_{3,s}^2}{n^2}$. Since $B_{4,s} + 7B_{3,s}^2 \le 7(B_{4,s} + B_{3,s}^2) = 7B_{5,s}$, this gives
		\begin{equation}
			\gamma_{s, h}(u, v) \le 7 B_{5,s}(D_{1,s}(h))^{l-2}\frac{1}{n^2}.
			\label{eq:cota_directa}
		\end{equation}
		
		\emph{Structural bound.} Since $i_u < j_1$, the blocks $\xi_{i_{1:u}}$ and $\xi_{j_{1:v}}$ are mutually independent and independent of $\mathbb{W}$. Hence $\E[G_{s, u} \mid \xi_{i_{1:u}}, \xi_{j_{1:v}}] = \E[G_{s, u} \mid \xi_{i_{1:u}}]$ and $\E[G_{s, v} \mid \xi_{i_{1:u}}, \xi_{j_{1:v}}] = \E[G_{s, v} \mid \xi_{j_{1:v}}]$ are independent and have zero covariance. By the law of total covariance, $(H_3)$, and Lemma~\ref{lem:truncado_elem}(iv):
		\[
		\gamma_{s, h}(u, v) = \abs{\E\big[\Cov(G_{s, u}, G_{s, v} \mid \xi_{i_{1:u}}, \xi_{j_{1:v}})\big]} \le 4\norm{G_{s, u}}_\infty \norm{G_{s, v}}_\infty a^k \le 4(D_{1,s}(h))^{l-2} B_{6,s}^2 \frac{M_{n,s}^2}{n^2 h^2} a^k.
		\]
		For $n \ge 3$ ($\log n > 1$) and $h \in \cH$ ($h \le (\log n)^{-2}$), we have $M_{n,s}^2 \le (\sigma_s + r_{\sup,s})^2(\log n)^2 \le (\sigma_s + r_{\sup,s})^2 h^{-1}$, whence
		\begin{equation}
			\gamma_{s, h}(u, v) \le (D_{1,s}(h))^{l-2}\frac{4 B_{6,s}^2(\sigma_s + r_{\sup,s})^2}{n^2 h^3} a^k.
			\label{eq:cota_estructural}
		\end{equation}
		
		\emph{Interpolation.} Combining \eqref{eq:cota_directa} and \eqref{eq:cota_estructural} with weights $(2/3, 1/3)$ and using $1 \le uv$:
		\begin{align*}
			\gamma_{s, h}(u, v)
			&= (\gamma_{s, h}(u, v))^{2/3}(\gamma_{s, h}(u, v))^{1/3} \\
			&\le (D_{1,s}(h))^{l-2}\frac{\big(14 B_{5,s} B_{6,s}(\sigma_s + r_{\sup,s})\big)^{2/3}}{n^2 h} a^{k/3}
			\le uv\,(D_{1,s}(h))^{u+v-2} D_{2,s}(h)\, a^{k/3}. \qedhere
		\end{align*}
	\end{proof}
	
	\begin{proposition}[Bernstein inequality for $S_{n,s}$]
		\label{prop:bernstein_S}
		Let $S_{n,s} = \sum_{i=1}^n Z_{i,s}$. Under $(H_1)$--$(H_5)$, for every $h \in \cH$, every $n \ge \max\{3, \lceil e^{(1 - r_{\sup,s})/\sigma_s}\rceil\}$ (which ensures $M_{n,s} \ge 1$), and every $t \ge 0$:
		\[
		\Prob(\abs{S_{n,s}} \ge t) \le 2\exp\!\left(-\frac{t^2/2}{\cA_{n,s} + \cB_{n,s}^{1/3} t^{5/3}}\right),
		\]
		where $\cA_{n,s} = \frac{A_{1,s}}{nh} + B_{8,s}\frac{(\log n)^{-1/2}}{nh}$ bounds $\Var(S_{n,s})$, $B_{8,s} = \frac{2B_{5,s}}{\abs{\log a}} + \frac{6B_{7,s}}{1 - a^{1/3}}$, and $\cB_{n,s} = B_s \frac{M_{n,s}}{nh}$ with $B_s = 2L_2(\sqrt{B_{7,s}} \vee B_{6,s})\!\left(\frac{2^5 B_{7,s} L_1}{A_{1,s}} \vee 1\right)$, $L_1 = \frac{6 a^{-1/3}}{1 \wedge \abs{\log a}}$, and $L_2 = \frac{6}{1 \wedge \abs{\log a}}$.
	\end{proposition}
	
	\begin{proof}
		We verify the three conditions of Proposition~\ref{prop:DN} with $\mu = 1$, $\nu = 0$, $\psi(u, v) = uv$, $K_0^2 = D_{2,s}(h)$, $M_0 = D_{1,s}(h)$, and $\rho(k) = a^{k/3}$:
		\begin{enumerate}[(i)]
			\item The product covariance bound holds directly by Proposition~\ref{prop:cov_productos}.
			\item For all $r \ge 0$, on $[k, k+1]$ we have $(k+1)^r a^{k/3} \le (y+1)^r a^{y/3} a^{-1/3}$. Integrating by parts $r$ times with $c = \abs{\log a}/3$, and using $(3/\abs{\log a})^j \le (3/(1 \wedge \abs{\log a}))^{r+1}$ and $r + 1 \le 2^{r+1}$:
			\begin{align*}
				\sum_{k=0}^\infty (k+1)^r a^{k/3}
				&\le a^{-1/3}\int_0^\infty (y+1)^r e^{-cy}\,dy
				\le a^{-1/3} r! \sum_{j=1}^{r+1}\left(\frac{3}{\abs{\log a}}\right)^j \\
				&\le a^{-1/3}\left(\frac{6}{1 \wedge \abs{\log a}}\right)^{r+1} r! = L_1 L_2^r r!.
			\end{align*}
			\item By Lemma~\ref{lem:truncado_elem}(iv), $\abs{Z_{i,s}} \le D_{1,s}(h)$, so $\E\abs{Z_{i,s}}^r \le (r!)^0 (D_{1,s}(h))^r$ for all $r \ge 0$.
		\end{enumerate}
		
		To bound $\Var(S_{n,s})$, we decompose $\Var(S_{n,s}) \le n\E[Z_{1,s}^2] + 2\sum_{i=1}^{n-1}\sum_{r=1}^{n-i}\abs{\Cov(Z_{i,s}, Z_{i+r,s})}$. By Lemma~\ref{lem:momentos_elem}(i)--(ii), $n\E[Z_{1,s}^2] \le n\E[G_s(W_1,\xi_1)^2] \le A_{1,s}/(nh)$. Splitting the covariances at $u_n = \lfloor (h\abs{\log a}(\log n)^{1/2})^{-1}\rfloor$, Lemma~\ref{lem:truncado_elem}(iii) bounds the lags $r \le u_n$ by $B_{5,s}/n^2$ and Proposition~\ref{prop:cov_productos} ($u=v=1$) bounds the lags $r > u_n$ by $\frac{B_{7,s}}{n^2 h} a^{r/3}$. Using $e^{-z} \le 1/z$ ($z > 0$) and $h \le (\log n)^{-2}$:
		\[
		a^{(u_n+1)/3} \le \exp\!\left(-\frac{1}{3h(\log n)^{1/2}}\right) \le \exp\!\left(-\frac{(\log n)^{3/2}}{3}\right) \le \frac{3}{(\log n)^{3/2}} \le \frac{3}{(\log n)^{1/2}} \qquad (n \ge 3),
		\]
		whence $2\sum_{i=1}^{n-1}\sum_{r=1}^{n-i}\abs{\Cov(Z_{i,s}, Z_{i+r,s})} \le B_{8,s}\frac{(\log n)^{-1/2}}{nh}$, proving $\Var(S_{n,s}) \le \cA_{n,s}$.
		
		Finally, since $M_{n,s} \ge 1$ and $h < 1$, we have $\sqrt{D_{2,s}(h)} = \frac{\sqrt{B_{7,s}}\sqrt{h}}{nh} \le \frac{\sqrt{B_{7,s}}M_{n,s}}{nh}$; moreover, $\cA_{n,s} \ge A_{1,s}/(nh)$ implies $\frac{2^5 n D_{2,s}(h) L_1}{\cA_{n,s}} \le \frac{2^5 B_{7,s} L_1}{A_{1,s}}$, so $\cB_{n,s}^* \le \cB_{n,s}$. Applying Proposition~\ref{prop:DN} to $S_{n,s}$ and $-S_{n,s}$ and adding gives the two-sided bound.
	\end{proof}
	
	\begin{corollary}
		\label{cor:bernstein_lambda}
		Under the assumptions of Proposition~\ref{prop:bernstein_S}, defining $\lambda_s(u) = \sqrt{2\cA_{n,s} u} + \cB_{n,s}(2u)^3$, it holds that
		\[
		\Prob\big(\abs{S_{n,s}} \ge \lambda_s(u)\big) \le 2\exp\!\left(-\frac{u}{2}\right), \qquad \forall u \ge 0.
		\]
	\end{corollary}
	
	\begin{proof}
		For all $u \ge 0$, $\lambda_s^2(u) \ge 2\cA_{n,s} u$ and $\lambda_s^{1/3}(u) \ge 2u \cB_{n,s}^{1/3}$, so that $\lambda_s^2(u) \ge 2u\cB_{n,s}^{1/3}\lambda_s^{5/3}(u)$. Adding both inequalities yields $\frac{\lambda_s^2(u)/2}{\cA_{n,s} + \cB_{n,s}^{1/3}\lambda_s^{5/3}(u)} \ge \frac{u}{2}$. Substituting $t = \lambda_s(u)$ into Proposition~\ref{prop:bernstein_S} completes the proof.
	\end{proof}
	
	\begin{lemma}[Asymptotic verification of the envelope $s_s$]
		\label{lem:asintotico_s}
		Let $s_s(u) = \sqrt{2\cA_{n,s} u} + 4\cB_{n,s}(2u)^3$ and $V_{1,s}(h') = \sqrt{2\gamma A_{1,s}\frac{\log n}{nh'}}(1 + \delta_n)$ with $\gamma > 2$ and $\delta_n = (\log n)^{-1/5}$. There exists an integer $n_0 \ge 3$ (independent of $h'$) such that
		\[
		s_s(\gamma\abs{\log h'}) \le V_{1,s}(h'), \qquad \forall n \ge n_0,\; \forall h' \in \cH.
		\]
	\end{lemma}
	
	\begin{proof}
		For $n \ge 3$ and every $h' \in \cH$, we have $\frac{(\log n)^8}{n} \le h' \le \frac{1}{(\log n)^2} < 1$, which implies $\abs{\log h'} = -\log h' \le \log n$, $\frac{(\log n)^4}{nh'} \le \frac{1}{\sqrt{nh'}}$, and $M_{n,s} \le (\sigma_s + r_{\sup,s})\log n$. Using $\sqrt{p + q} \le \sqrt{p} + \sqrt{q}$:
		\begin{align*}
			s_s(\gamma\abs{\log h'})
			&\le \sqrt{2\gamma\left(\frac{A_{1,s}}{nh'} + B_{8,s}\frac{(\log n)^{-1/2}}{nh'}\right)\log n} + 4(2\gamma)^3 B_s(\sigma_s + r_{\sup,s})\frac{(\log n)^4}{nh'} \\
			&\le \sqrt{2\gamma A_{1,s}\frac{\log n}{nh'}} + \sqrt{2\gamma B_{8,s}\frac{(\log n)^{1/2}}{nh'}} + \frac{4(2\gamma)^3 B_s(\sigma_s + r_{\sup,s})}{\sqrt{nh'}} \\
			&= \sqrt{2\gamma A_{1,s}\frac{\log n}{nh'}}\left(1 + \alpha_s (\log n)^{-1/4} + \beta_s (\log n)^{-1/2}\right),
		\end{align*}
		where $\alpha_s = \sqrt{B_{8,s}/A_{1,s}}$ and $\beta_s = \frac{4(2\gamma)^3 B_s(\sigma_s + r_{\sup,s})}{\sqrt{2\gamma A_{1,s}}}$ do not depend on $n$ or $h'$. Choosing
		\[
		n_0 = \max\!\left\{3,\; \left\lceil \exp\!\big((2\alpha_s)^{20}\big)\right\rceil,\; \left\lceil \exp\!\big((2\beta_s)^{10/3}\big)\right\rceil\right\},
		\]
		for all $n \ge n_0$ we have $\alpha_s(\log n)^{-1/4} \le \delta_n/2$ and $\beta_s(\log n)^{-1/2} \le \delta_n/2$, yielding $s_s(\gamma\abs{\log h'}) \le V_{1,s}(h')$.
	\end{proof}
	
	%==============================================================================
	\section{Oracle Inequalities and Ratio Control in the Observable Regime}
	\label{sec:observable}
	%==============================================================================
	
	We define the local uniform bias measures on $B(x)$:
	\[
	C_s(h) = \max_{u \in B(x)} \abs{(K_h * m_s)(u) - m_s(u)}, \qquad
	C_s^*(h^*) = \max_{u \in B(x)} \abs{(K_{h^*} * f_s)(u) - f_s(u)}.
	\]
	
	Before introducing the oracle inequalities with their explicit constants ($A_{6,s}, A_{7,s}, A_{8,s}$), it is useful to keep in mind the overall logic of this section: we first control the numerator $\hat{m}_{s,\hat{h}_s}$ and the denominator $\hat{f}_{s,\hat{h}_s^*}$ separately, and then transfer both bounds to the ratio $\hat{r}_{s,\hat{h}_s/\hat{h}_s^*}$ by relying on the lower truncation $(\log n)^{-1}$ as a safety floor against small values of $f_s(x)$.
	
	\begin{theorem}[Oracle inequality for the numerator $\hat{m}_{s, \hat{h}_s}$]
		\label{thm:oraculo_m}
		Under $(H_1)$--$(H_5)$, for sufficiently large $n$, the estimator $\hat{m}_{s, \hat{h}_s}(x)$ with $\hat{h}_s$ given by \eqref{eq:GL_teorico} satisfies
		\[
		\left(\E\big[(m_s(x) - \hat{m}_{s, \hat{h}_s}(x))^2\big]\right)^{1/2}
		\le \min_{h \in \cH}\left(A_{6,s} C_s(h) + A_{7,s}(1 + \delta_n)\frac{(\log n)^{1/2}}{(nh)^{1/2}}\right) + A_{8,s}\frac{(\log n)^{1/2}}{n^{1/2}},
		\]
		where $A_{6,s} = 1 + 2\norm{K}_1$, $A_{7,s} = \sqrt{A_{1,s} + A_{2,s}} + 2\sqrt{2\gamma A_{1,s}}(1 + \norm{K}_1)$, and $A_{8,s} = 2\sqrt{A_{5,s}}(1 + \norm{K}_1) > 0$.
	\end{theorem}
	
	\begin{proof}
		Let $h \in \cH$ be arbitrary. By the triangle inequality, the symmetry $\hat{m}_{s, h, \hat{h}_s}(x) = \hat{m}_{s, \hat{h}_s, h}(x)$, and the minimality property $A_s(\hat{h}_s, x) + V_s(\hat{h}_s) \le A_s(h, x) + V_s(h)$:
		\begin{align}
			\abs{m_s(x) - \hat{m}_{s, \hat{h}_s}(x)}
			&\le \abs{m_s(x) - \hat{m}_{s, h}(x)} + \abs{\hat{m}_{s, h}(x) - \hat{m}_{s, h, \hat{h}_s}(x)} + \abs{\hat{m}_{s, \hat{h}_s}(x) - \hat{m}_{s, h, \hat{h}_s}(x)} \nonumber \\
			&\le \abs{m_s(x) - \hat{m}_{s, h}(x)} + A_s(\hat{h}_s, x) + V_s(h) + A_s(h, x) + V_s(\hat{h}_s) \nonumber \\
			&\le \abs{m_s(x) - \hat{m}_{s, h}(x)} + 2\big(A_s(h, x) + V_s(h)\big).
			\label{eq:descomp_puntual_m}
		\end{align}
		We decompose $V_s(h') = V_{1,s}(h') + V_{2,s}(h')$ with $V_{1,s}(h') = \sqrt{2\gamma A_{1,s}\frac{\log n}{nh'}}(1+\delta_n)$ and $V_{2,s}(h') = \norm{K}_1 V_{1,s}(h')$. For each $h' \in \cH$, using $\E[\hat{m}_{s, h}(x)] = (K_h * m_s)(x)$ and $\operatorname{supp}(K) \subseteq [-1, 1]$ (so $x - h'w \in B(x)$):
		\[
		\abs{\E\hat{m}_{s, h, h'}(x) - \E\hat{m}_{s, h'}(x)} = \abs{K_{h'} * (K_h * m_s - m_s)(x)} \le \norm{K}_1 C_s(h).
		\]
		It follows that $A_s(h, x) \le T_{1,s} + T_{2,s} + C_s(h)\norm{K}_1$, where
		\begin{align*}
			T_{1,s} &= \max_{h' \in \cH}\big\{\abs{\hat{m}_{s, h'}(x) - \E\hat{m}_{s, h'}(x)} - V_{1,s}(h')\big\}_+, \\
			T_{2,s} &= \max_{h' \in \cH}\big\{\abs{\hat{m}_{s, h, h'}(x) - \E\hat{m}_{s, h, h'}(x)} - V_{2,s}(h')\big\}_+.
		\end{align*}
		Taking the $L_2$ norm in \eqref{eq:descomp_puntual_m} gives:
		\begin{equation}
			\norm{m_s(x) - \hat{m}_{s, \hat{h}_s}(x)}_{L_2} \le \norm{m_s(x) - \hat{m}_{s, h}(x)}_{L_2} + 2\norm{T_{1,s}}_{L_2} + 2\norm{T_{2,s}}_{L_2} + 2\norm{K}_1 C_s(h) + 2V_s(h).
			\label{eq:L2_intermedia_m}
		\end{equation}
		
		To bound $\E[T_{1,s}^2]$, we introduce the truncated estimator
		\[
		\tilde{m}_{s, h'}(x) = \frac{1}{n}\sum_{i=1}^n K_{h'}(x - X_i) Y_i \1_{\{S_i = s\}}\1_{\{\abs{Y_i} \le M_{n,s}\}}.
		\]
		Replacing the maximum over $\cH$ by the sum and using $(a+b)^2 \le 2a^2 + 2b^2$:
		\[
		\E[T_{1,s}^2] \le 2\sum_{h' \in \cH} \Delta_{1,s}(h') + 2\sum_{h' \in \cH} \Delta_{2,s}(h'),
		\]
		where $\Delta_{1,s}(h') = \E\big[\{\abs{\tilde{m}_{s, h'}(x) - \E\tilde{m}_{s, h'}(x)} - V_{1,s}(h')\}_+^2\big]$ and $\Delta_{2,s}(h') = \Var(\hat{m}_{s, h'}(x) - \tilde{m}_{s, h'}(x))$.
		
		\emph{Control of $\Delta_{2,s}(h')$.} Let $\eta_{i,s} = K_{h'}(x - X_i) Y_i \1_{\{S_i = s\}}\1_{\{\abs{Y_i} > M_{n,s}\}}$. By Cauchy--Schwarz, the fourth moment of $Y_1 \mid S_1 = s$ ($\E[Y_1^4 \mid S_1 = s] \le 8(r_{\sup,s}^4 + 3\sigma_s^4)$), and the Gaussian tail bound $\Prob(\abs{Y_1} > M_{n,s} \mid S_1 = s) \le \Prob(\abs{\xi_1} > \log n) \le \frac{2}{\sqrt{2\pi}}\frac{e^{-(\log n)^2/2}}{\log n}$:
		\[
		\Delta_{2,s}(h') \le \E[\eta_{1,s}^2] \le \frac{\norm{K}_\infty^2}{(h')^2}\big(\E[Y_1^4 \1_{\{S_1 = s\}}]\big)^{1/2}\big(\Prob(\abs{Y_1} > M_{n,s}, S_1 = s)\big)^{1/2} \le \frac{B_{9,s}}{(h')^2}\frac{e^{-(\log n)^2/4}}{(\log n)^{1/2}}.
		\]
		Since $\sum_{h' \in \cH} (h')^{-2} \le \sum_{i=0}^M e^{2i} \le \frac{e^{2(M+1)}}{e^2 - 1} \le \frac{n^2}{2}$ for large $n$ and $n^2 e^{-(\log n)^2/4}(\log n)^{-1/2} \le n^{-1}$ for $n \ge e^{12}$, it follows that $\sum_{h' \in \cH} \Delta_{2,s}(h') \le \frac{B_{9,s}}{2n}$.
		
		\emph{Control of $\Delta_{1,s}(h')$.} Writing $S_{n,s} = \tilde{m}_{s, h'}(x) - \E\tilde{m}_{s, h'}(x)$, using the identity $\E[W_+^2] = \int_0^\infty \Prob(W > t^{1/2})\,dt$, Lemma~\ref{lem:asintotico_s} ($V_{1,s}(h') \ge s_s(\gamma\abs{\log h'})$ for $n \ge n_0$), and the change of variable $t^{1/2} = s_s(u)$ (with $s_s(p) + s_s(q) \ge \lambda_s(p+q)$ by subadditivity of the square root and $(p+q)^3 \le 4(p^3+q^3)$, and $2s_s(u)s_s'(u) \le 6 s_s^2(u)/u \le 6(4\cA_{n,s} + 2^{11}\cB_{n,s}^2 u^5)$):
		\begin{align*}
			\Delta_{1,s}(h')
			&\le \int_0^\infty \Prob\big(\abs{S_{n,s}} > \lambda_s(\gamma\abs{\log h'} + u)\big)\, 2s_s(u)s_s'(u)\,du \\
			&\le 2 e^{-\frac{\gamma}{2}\abs{\log h'}}\int_0^\infty 6\big(4\cA_{n,s} + 2^{11}\cB_{n,s}^2 u^5\big) e^{-u/2}\,du \\
			&= 6\big(2^4 \cA_{n,s} + 5!\, 2^{18} \cB_{n,s}^2\big)(h')^{\gamma/2}.
		\end{align*}
		Using $\cB_{n,s}^2 = B_s^2\frac{M_{n,s}^2}{(nh')^2} \le B_s^2(\sigma_s + r_{\sup,s})^2\frac{\log n}{nh'}$ (since $nh' \ge (\log n)^8 \ge \log n$) and summing over $h' \in \cH \subset \{e^{-i}\}_{i\ge 0}$ with $\gamma > 2$:
		\[
		\sum_{h' \in \cH} \Delta_{1,s}(h') \le \frac{6\big(2^4(A_{1,s} + B_{8,s}) + 5!\,2^{18}B_s^2(\sigma_s + r_{\sup,s})^2\big)}{1 - e^{-(\gamma - 2)/2}}\frac{\log n}{n} = B_{10,s}\frac{\log n}{n},
		\]
		whence $\E[T_{1,s}^2] \le A_{5,s}\frac{\log n}{n}$ with $A_{5,s} = B_{9,s} + 2B_{10,s}$.
		
		\emph{Control of $T_{2,s}$ and assembly.} Repeating the argument with the convolved kernel $K_{h, h'} = K_h * K_{h'}$ and applying Young's inequality $\norm{K_{h, h'}}_p \le \norm{K_{h'}}_p \norm{K}_1$ ($p \in \{1, 2, \infty\}$), we obtain $\E[T_{2,s}^2] \le A_{5,s}\norm{K}_1^2 \frac{\log n}{n}$. Finally, combining Proposition~\ref{prop:varianza_m} with $\abs{\E\hat{m}_{s, h}(x) - m_s(x)} \le C_s(h)$ yields $\norm{m_s(x) - \hat{m}_{s, h}(x)}_{L_2} \le C_s(h) + \sqrt{A_{1,s} + A_{2,s}}(nh)^{-1/2}$. Substituting these bounds into \eqref{eq:L2_intermedia_m} and taking the minimum over $h \in \cH$ proves the theorem.
	\end{proof}
	
	\begin{proposition}[Oracle inequality for the denominator $\hat{f}_{s, \hat{h}_s^*}$]
		\label{prop:oraculo_f}
		Under $(H_1)$, $(H_2)$, $(H_3)$, and $(H_5)$, for sufficiently large $n$:
		\[
		\left(\E\big[(f_s(x) - \hat{f}_{s, \hat{h}_s^*}(x))^2\big]\right)^{1/2}
		\le \min_{h^* \in \cH^*}\left(A_{6,s}^* C_s^*(h^*) + A_{7,s}^*(1 + \delta_n^*)\frac{(\log n)^{1/2}}{(nh^*)^{1/2}}\right) + \frac{A_{8,s}^*}{n^{1/2}},
		\]
		where $A_{6,s}^* = 1 + 2\norm{K}_1$, $A_{7,s}^* = \sqrt{A_{1,s}^* + C_{6,s}^*} + 2\sqrt{2\gamma^* A_{1,s}^*}(1 + \norm{K}_1)$, and $A_{8,s}^* = 2\sqrt{A_{5,s}^*}(1 + \norm{K}_1) > 0$.
	\end{proposition}
	
	\begin{proof}
		Fixing $h^* \in \cH^*$, the same triangle-inequality argument as in \eqref{eq:descomp_puntual_m}--\eqref{eq:L2_intermedia_m}, using $\E[\hat{f}_{s, h}(x)] = (K_h * f_s)(x)$ and $V_s^*(h') = V_{1,s}^*(h') + V_{2,s}^*(h')$ with $V_{2,s}^*(h') = \norm{K}_1 V_{1,s}^*(h')$, leads to
		\[
		\norm{f_s(x) - \hat{f}_{s, \hat{h}_s^*}(x)}_{L_2} \le \norm{f_s(x) - \hat{f}_{s, h^*}(x)}_{L_2} + 2\norm{T_{1,s}^*}_{L_2} + 2\norm{T_{2,s}^*}_{L_2} + 2\norm{K}_1 C_s^*(h^*) + 2V_s^*(h^*),
		\]
		where
		\begin{align*}
			T_{1,s}^* &= \max_{h' \in \cH^*}\big\{\abs{\hat{f}_{s, h'}(x) - \E\hat{f}_{s, h'}(x)} - V_{1,s}^*(h')\big\}_+, \\
			T_{2,s}^* &= \max_{h' \in \cH^*}\big\{\abs{\hat{f}_{s, h^*, h'}(x) - \E\hat{f}_{s, h^*, h'}(x)} - V_{2,s}^*(h')\big\}_+.
		\end{align*}
		
		Because there are no unbounded errors, the summands $W_{i,s} = \frac{1}{n}\big(K_{h'}(x - X_i)\1_{\{S_i = s\}} - \E[K_{h'}(x - X_i)\1_{\{S_i = s\}}]\big)$ of $S_{n,s}^* = \sum_{i=1}^n W_{i,s}$ are deterministically bounded by $\frac{2\norm{K}_\infty}{nh'}$, with no truncation needed. For the variance, $n\E[W_{1,s}^2] \le A_{1,s}^*/(nh')$; splitting the covariances at $u_n = \lfloor 3\log(1/h')/\abs{\log a}\rfloor$, lags $1 \le k \le u_n$ are bounded by $\norm{K}_1^2(Q + f_{\sup,s}^2)$ and lags $k > u_n$ by $4\norm{K}_\infty^2 (h')^{-2} a^k$ (with $a^{u_n+1} < (h')^3$). Since $h' \le h_{\max}^* = e^{-\sqrt{\log n}}$, both $h'\log(1/h')$ and $(h')^2$ are $O((\log n)^{-1}) = O((\delta_n^*)^2)$, so there exists $C_{6,s}^* > 0$ such that
		\[
		\Var(S_{n,s}^*) \le \cA_{n,s}^* = \frac{A_{1,s}^*}{nh'} + C_{6,s}^*\frac{(\delta_n^*)^2}{nh'}.
		\]
		By Proposition~\ref{prop:DN} (without the logarithmic factor $M_{n,s}$), there exists $C_{7,s}^* > 0$ such that, with $\cB_{n,s}^* = \frac{C_{7,s}^*}{nh'}$ and $\lambda_s^*(u) = \sqrt{2\cA_{n,s}^* u} + \cB_{n,s}^*(2u)^3$,
		\begin{equation}
			\Prob\big(\abs{S_{n,s}^*} \ge \lambda_s^*(u)\big) \le 2\exp\!\left(-\frac{u}{2}\right), \qquad \forall u \ge 0.
			\label{eq:bernstein_f}
		\end{equation}
		Defining $s_s^*(u) = \sqrt{2\cA_{n,s}^* u} + 4\cB_{n,s}^*(2u)^3$, for all $h' \in \cH^*$ ($n \ge 3$) we have $\abs{\log h'} \le \log n$ and $nh' \ge e^{\sqrt{\log n} - 1}$, so using $\sqrt{1 + z} \le 1 + z/2$ ($z \ge 0$):
		\[
		s_s^*(\gamma^*\abs{\log h'}) \le \sqrt{2\gamma^* A_{1,s}^*\frac{\log n}{nh'}}\left(1 + \frac{C_{6,s}^*}{2A_{1,s}^*}(\delta_n^*)^2 + \frac{4C_{7,s}^*(2\gamma^*)^3}{\sqrt{2\gamma^* A_{1,s}^*}}\frac{(\log n)^{5/2}}{\sqrt{nh'}}\right) \le V_{1,s}^*(h')
		\]
		for sufficiently large $n$ (since $(\delta_n^*)^2 = o(\delta_n^*)$ and $(\log n)^{5/2} e^{-\frac{1}{2}(\sqrt{\log n}-1)} = o(\delta_n^*)$). Integrating the tails with $t^{1/2} = s_s^*(u)$, using $(\cB_{n,s}^*)^2 \le (C_{7,s}^*)^2/(nh')$ ($nh' \ge 1$), and summing over $\cH^* \subset \{2^{-k}\}_{k\ge 0}$ with $\gamma^* > 2$:
		\[
		\E\big[(T_{1,s}^*)^2\big] \le \frac{6\big(2^4(A_{1,s}^* + C_{6,s}^*) + 5!\,2^{18}(C_{7,s}^*)^2\big)}{n}\sum_{k=0}^\infty \left(2^{-\frac{\gamma^*-2}{2}}\right)^k = \frac{A_{5,s}^*}{n},
		\]
		and analogously $\E[(T_{2,s}^*)^2] \le A_{5,s}^*\norm{K}_1^2/n$. Combining these bounds with $\norm{f_s(x) - \hat{f}_{s, h^*}(x)}_{L_2} \le C_s^*(h^*) + \sqrt{A_{1,s}^* + C_{6,s}^*}(nh^*)^{-1/2}$ and taking the minimum over $h^* \in \cH^*$ concludes the proof.
	\end{proof}
	
	\begin{proposition}[Lower-deviation control for the denominator]
		\label{prop:desv_inf}
		Assume $(H_1)$, $(H_2)$, $(H_3)$, and $(H_5)$, and let $f_s \in \Sigma(\beta_{2,s}, L_{2,s})$ with $0 < \beta_{2,s} \le m_0$ and $L_{2,s} > 0$. For $\Omega_{s, h^*} = \{\hat{f}_{s, h^*}(x) \ge f_{\inf, s}/2\}$, there exists a constant $B_{11,s} > 0$ such that for all $n \ge 2$:
		\begin{enumerate}[(i)]
			\item $\Prob(\Omega_{s, h^*}^c) \le B_{11,s} n^{-13}$, for every $h^* \in [h_{\min}^*, h_{\max}^*]$;
			\item $\Prob(\Omega_{s, \hat{h}_s^*}^c) \le B_{11,s} n^{-12}$, for any random bandwidth $\hat{h}_s^*$ taking values in $\cH^*$.
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		(i) Let $h^* \in [h_{\min}^*, h_{\max}^*]$ be arbitrary. Writing $S_{n,s}^* = \hat{f}_{s, h^*}(x) - \E[\hat{f}_{s, h^*}(x)]$ and $b_s(x) = \E[\hat{f}_{s, h^*}(x)] - f_s(x)$, we have $\Omega_{s, h^*}^c = \{S_{n,s}^* < f_{\inf, s}/2 - f_s(x) - b_s(x)\}$. By $(H_1)$, $f_s(x) \ge f_{\inf, s}$, and by Proposition~\ref{prop:sesgo}(ii), $\abs{b_s(x)} \le A_{0,s}^*(h_{\max}^*)^{\beta_{2,s}} = A_{0,s}^* e^{-\beta_{2,s}\sqrt{\log n}} \to 0$. There exists $n_1 \ge 3$ (independent of $h^*$) such that $\abs{b_s(x)} < f_{\inf, s}/4$ for all $n \ge n_1$, whence $\Omega_{s, h^*}^c \subseteq \{-S_{n,s}^* > f_{\inf, s}/4\}$.
		
		Evaluating $\lambda_s^*(t)$ from \eqref{eq:bernstein_f} at $t_0 = 26\log n$ and using $nh^* \ge e^{\sqrt{\log n}-1}$ and $\delta_n^* \le 1$:
		\[
		\lambda_s^*(t_0) \le \sqrt{\frac{52(A_{1,s}^* + C_{6,s}^*)\log n}{e^{\sqrt{\log n}-1}}} + \frac{C_{7,s}^*(52\log n)^3}{e^{\sqrt{\log n}-1}} \xrightarrow[n\to\infty]{} 0
		\]
		uniformly in $h^* \in [h_{\min}^*, h_{\max}^*]$. There exists $n_2 \ge n_1$ such that $\lambda_s^*(t_0) < f_{\inf, s}/4$ for all $n \ge n_2$. By the one-sided bound in \eqref{eq:bernstein_f} applied to $-S_{n,s}^*$,
		\[
		\Prob(\Omega_{s, h^*}^c) \le \Prob\big(-S_{n,s}^* \ge \lambda_s^*(t_0)\big) \le e^{-t_0/2} = n^{-13}, \qquad \forall n \ge n_2.
		\]
		For $2 \le n < n_2$, $\Prob(\Omega_{s, h^*}^c) \le 1 \le n_2^{13} n^{-13}$. Taking $B_{11,s} = n_2^{13}$ establishes (i).
		
		(ii) Since $\hat{h}_s^* \in \cH^*$, we have $\Omega_{s, \hat{h}_s^*}^c \subseteq \bigcup_{h^* \in \cH^*} \Omega_{s, h^*}^c$. Because $h_{\min}^* > n^{-1}$ for $n \ge 3$, every $2^{-k} \in \cH^*$ satisfies $0 \le k < \log_2 n$, so that $\abs{\cH^*} \le \lfloor \log_2 n \rfloor + 1 \le n$ ($n \ge 2$). By subadditivity and part (i), $\Prob(\Omega_{s, \hat{h}_s^*}^c) \le \abs{\cH^*} B_{11,s} n^{-13} \le B_{11,s} n^{-12}$.
	\end{proof}
	
	\intuition{Safety floor and control on continuous intervals}{In Proposition~\ref{prop:transferencia}, lower truncation of the denominator at $(\log n)^{-1}$ ensures that, even on the unlikely event $\Omega_{s,\tilde{h}^*}^c$ where the density estimator drops below $f_{\inf,s}/2$, the ratio does not explode and its residual contribution is of order $O(n^{-4})$. Likewise, formulating the transfer inequality over the continuous intervals $[h_{\min}, h_{\max}] \times [h_{\min}^*, h_{\max}^*]$ guarantees that this control mechanism remains valid when comparing bandwidths across the entire admissible range, both for the non-adaptive optimal bandwidths and for the geometric grids $\cH$ and $\cH^*$.}
	
	\begin{proposition}[Transfer inequality for the ratio estimator]
		\label{prop:transferencia}
		Under $(H_1)$--$(H_5)$ and $f_s \in \Sigma(\beta_{2,s}, L_{2,s})$ with $0 < \beta_{2,s} \le m_0$, $L_{2,s} > 0$, let $F_{1,s} = \frac{8}{f_{\inf, s}^2}$ and $F_{2,s} = \frac{8r_{\sup, s}^2}{f_{\inf, s}^2}$. There exists $F_{3,s} > 0$ such that for all $n \ge \max\{3, \lceil e^{2/f_{\inf, s}}\rceil\}$:
		\begin{enumerate}[(i)]
			\item For every fixed pair $(h, h^*) \in [h_{\min}, h_{\max}] \times [h_{\min}^*, h_{\max}^*]$:
			\[
			\E\!\left[\big(r_s(x) - \hat{r}_{s, h/h^*}(x)\big)^2\right] \le F_{1,s}\E\!\left[\big(m_s(x) - \hat{m}_{s, h}(x)\big)^2\right] + F_{2,s}\E\!\left[\big(f_s(x) - \hat{f}_{s, h^*}(x)\big)^2\right] + \frac{F_{3,s}}{n^4}.
			\]
			\item For any pair of random bandwidths $(\hat{h}_s, \hat{h}_s^*) \in \cH \times \cH^*$:
			\[
			\E\!\left[\big(r_s(x) - \hat{r}_{s, \hat{h}_s/\hat{h}_s^*}(x)\big)^2\right] \le F_{1,s}\E\!\left[\big(m_s(x) - \hat{m}_{s, \hat{h}_s}(x)\big)^2\right] + F_{2,s}\E\!\left[\big(f_s(x) - \hat{f}_{s, \hat{h}_s^*}(x)\big)^2\right] + \frac{F_{3,s}}{n^4}.
			\]
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		Let $(\tilde{h}, \tilde{h}^*)$ be either a fixed pair $(h, h^*) \in [h_{\min}, h_{\max}] \times [h_{\min}^*, h_{\max}^*]$ or a random pair $(\hat{h}_s, \hat{h}_s^*) \in \cH \times \cH^*$. In both cases, $\tilde{h} \ge h_{\min}$, $\tilde{h}^* \ge h_{\min}^*$, and $\Prob(\Omega_{s, \tilde{h}^*}^c) \le B_{11,s} n^{-12}$ by Proposition~\ref{prop:desv_inf} (with $n^{-13} \le n^{-12}$ in the fixed case). Moreover, $n \ge \max\{3, \lceil e^{2/f_{\inf, s}}\rceil\}$ ensures $\frac{1}{\log n} < \frac{f_{\inf, s}}{2}$ and $\log n > 1$.
		
		Using $r_s(x) = m_s(x)/f_s(x)$ and adding and subtracting $m_s(x)/\bar{f}_{s, \tilde{h}^*}(x)$:
		\[
		r_s(x) - \hat{r}_{s, \tilde{h}/\tilde{h}^*}(x) = \frac{1}{\bar{f}_{s, \tilde{h}^*}(x)}\big(m_s(x) - \hat{m}_{s, \tilde{h}}(x)\big) + \frac{r_s(x)}{\bar{f}_{s, \tilde{h}^*}(x)}\big(\bar{f}_{s, \tilde{h}^*}(x) - f_s(x)\big).
		\]
		By $(a+b)^2 \le 2a^2 + 2b^2$ and $(H_4)$:
		\begin{equation}
			\E\!\left[\big(r_s(x) - \hat{r}_{s, \tilde{h}/\tilde{h}^*}(x)\big)^2\right]
			\le 2\E\!\left[\frac{(m_s(x) - \hat{m}_{s, \tilde{h}}(x))^2}{(\bar{f}_{s, \tilde{h}^*}(x))^2}\right] + 2r_{\sup, s}^2 \E\!\left[\frac{(\bar{f}_{s, \tilde{h}^*}(x) - f_s(x))^2}{(\bar{f}_{s, \tilde{h}^*}(x))^2}\right].
			\label{eq:descomp_cociente}
		\end{equation}
		We split each expectation over $\Omega_{s, \tilde{h}^*}$ and $\Omega_{s, \tilde{h}^*}^c$. On $\Omega_{s, \tilde{h}^*}$, since $(\log n)^{-1} < f_{\inf, s}/2$, we have $\bar{f}_{s, \tilde{h}^*}(x) = \hat{f}_{s, \tilde{h}^*}(x) \ge f_{\inf, s}/2$, which bounds the contributions on $\Omega_{s, \tilde{h}^*}$ by $\frac{4}{f_{\inf, s}^2}\E[(m_s(x) - \hat{m}_{s, \tilde{h}}(x))^2]$ and $\frac{4}{f_{\inf, s}^2}\E[(f_s(x) - \hat{f}_{s, \tilde{h}^*}(x))^2]$, respectively.
		
		On $\Omega_{s, \tilde{h}^*}^c$, since $\bar{f}_{s, \tilde{h}^*}(x) \ge (\log n)^{-1}$ and $\abs{m_s(x)} \le r_{\sup,s} f_{\sup,s}$:
		\[
		\E\!\left[\frac{(m_s(x) - \hat{m}_{s, \tilde{h}}(x))^2}{(\bar{f}_{s, \tilde{h}^*}(x))^2}\1_{\Omega_{s, \tilde{h}^*}^c}\right] \le 2(\log n)^2 (r_{\sup,s} f_{\sup,s})^2 \Prob(\Omega_{s, \tilde{h}^*}^c) + 2(\log n)^2 I_{1,s},
		\]
		where $I_{1,s} = \E[(\hat{m}_{s, \tilde{h}}(x))^2 \1_{\Omega_{s, \tilde{h}^*}^c}]$. Since $\abs{\hat{m}_{s, \tilde{h}}(x)} \le \frac{\norm{K}_\infty}{nh_{\min}}\sum_{i=1}^n \abs{Y_i}\1_{\{S_i = s\}}$, applying Cauchy--Schwarz, Jensen's inequality $\big(\sum_{i=1}^n a_i\big)^4 \le n^3 \sum_{i=1}^n a_i^4$, $\E[Y_i^4 \1_{\{S_i = s\}}] \le 8\pi_s(r_{\sup,s}^4 + 3\sigma_s^4)$, and $\Prob(\Omega_{s, \tilde{h}^*}^c) \le B_{11,s} n^{-12}$:
		\[
		2(\log n)^2 I_{1,s} \le 2(\log n)^2 \frac{\norm{K}_\infty^2 \sqrt{8\pi_s(r_{\sup,s}^4 + 3\sigma_s^4)}}{(\log n)^{16} n^{-2}} B_{11,s}^{1/2} n^{-6} = \frac{2\norm{K}_\infty^2 B_{11,s}^{1/2}\sqrt{8\pi_s(r_{\sup,s}^4 + 3\sigma_s^4)}}{(\log n)^{14}}\,n^{-4}.
		\]
		Since $\log n > 1$ and $(\log n)^2 n^{-12} \le n^{-4}$, the first remainder is bounded by $\bar{F}_{1,s} n^{-4}$ with $\bar{F}_{1,s} = 2B_{11,s}(r_{\sup,s} f_{\sup,s})^2 + 2\norm{K}_\infty^2 B_{11,s}^{1/2}\sqrt{8\pi_s(r_{\sup,s}^4 + 3\sigma_s^4)}$.
		
		For the second term on $\Omega_{s, \tilde{h}^*}^c$, since $\abs{\hat{f}_{s, \tilde{h}^*}(x)} \le \norm{K}_\infty / h_{\min}^* < \norm{K}_\infty n$ ($n \ge 3$), we have $(\bar{f}_{s, \tilde{h}^*}(x))^2 \le (\norm{K}_\infty^2 \vee 1)n^2$, whence
		\[
		\E\!\left[\frac{(\bar{f}_{s, \tilde{h}^*}(x) - f_s(x))^2}{(\bar{f}_{s, \tilde{h}^*}(x))^2}\1_{\Omega_{s, \tilde{h}^*}^c}\right]
		\le 2B_{11,s}\big((\norm{K}_\infty^2 \vee 1) + f_{\sup,s}^2\big)(\log n)^2 n^{-10} \le \frac{\bar{F}_{2,s}}{n^4},
		\]
		with $\bar{F}_{2,s} = 2B_{11,s}\big((\norm{K}_\infty^2 \vee 1) + f_{\sup,s}^2\big)$. Substituting into \eqref{eq:descomp_cociente} and setting $F_{3,s} = 2\bar{F}_{1,s} + 2r_{\sup,s}^2 \bar{F}_{2,s} > 0$ proves (i) and (ii).
	\end{proof}
	
	\begin{theorem}[Explicit oracle inequality for the ratio estimator]
		\label{thm:oraculo_cociente}
		Under the assumptions of Proposition~\ref{prop:transferencia}, for sufficiently large $n$ the ratio estimator $\hat{r}_{s, \hat{h}_s/\hat{h}_s^*}(x)$ satisfies
		\begin{align*}
			\left(\E\!\left[\big(r_s(x) - \hat{r}_{s, \hat{h}_s/\hat{h}_s^*}(x)\big)^2\right]\right)^{1/2}
			&\le \sqrt{F_{1,s}}\min_{h \in \cH}\left(A_{6,s} C_s(h) + A_{7,s}(1 + \delta_n)\frac{(\log n)^{1/2}}{(nh)^{1/2}}\right) \\
			&\quad + \sqrt{F_{2,s}}\min_{h^* \in \cH^*}\left(A_{6,s}^* C_s^*(h^*) + A_{7,s}^*(1 + \delta_n^*)\frac{(\log n)^{1/2}}{(nh^*)^{1/2}}\right) \\
			&\quad + R_s\frac{(\log n)^{1/2}}{n^{1/2}},
		\end{align*}
		where $R_s = \sqrt{F_{1,s}} A_{8,s} + \sqrt{F_{2,s}} A_{8,s}^* + \sqrt{F_{3,s}} > 0$.
	\end{theorem}
	
	\begin{proof}
		Taking square roots in Proposition~\ref{prop:transferencia}(ii) and applying subadditivity $\sqrt{a + b + c} \le \sqrt{a} + \sqrt{b} + \sqrt{c}$ ($a,b,c \ge 0$):
		\[
		\norm{r_s(x) - \hat{r}_{s, \hat{h}_s/\hat{h}_s^*}(x)}_{L_2} \le \sqrt{F_{1,s}}\norm{m_s(x) - \hat{m}_{s, \hat{h}_s}(x)}_{L_2} + \sqrt{F_{2,s}}\norm{f_s(x) - \hat{f}_{s, \hat{h}_s^*}(x)}_{L_2} + \frac{\sqrt{F_{3,s}}}{n^2}.
		\]
		Substituting Theorem~\ref{thm:oraculo_m} and Proposition~\ref{prop:oraculo_f}, and noting that $n^{-2} < n^{-1/2} < (\log n/n)^{1/2}$ for $n \ge 3$, the three remainders are bounded by $R_s(\log n/n)^{1/2}$, which proves the theorem.
	\end{proof}
	
	\begin{corollary}[Consistency in mean square and in probability]
		\label{cor:consistencia}
		Under the assumptions of Proposition~\ref{prop:transferencia}, if in addition $m_s \in \Sigma(\beta_{1,s}, L_{1,s})$ with $0 < \beta_{1,s} \le m_0$ and $L_{1,s} > 0$, then for every sequence $(h_n, h_n^*) \in [h_{\min}, h_{\max}] \times [h_{\min}^*, h_{\max}^*]$ it holds that $\E\big[(\hat{r}_{s, h_n/h_n^*}(x) - r_s(x))^2\big] \to 0$ and, consequently, $\hat{r}_{s, h_n/h_n^*}(x) \xrightarrow{\Prob} r_s(x)$ as $n \to \infty$.
	\end{corollary}
	
	\begin{proof}
		Membership in $[h_{\min}, h_{\max}] \times [h_{\min}^*, h_{\max}^*]$ implies $h_n \to 0$, $h_n^* \to 0$, $nh_n \to \infty$, and $nh_n^* \to \infty$. By the bias--variance decomposition together with Propositions~\ref{prop:sesgo} and \ref{prop:varianza_m} (and the variance bound for $\hat{f}_{s, h^*}$ in Proposition~\ref{prop:oraculo_f}), for $n \ge 4$:
		\begin{align}
			\E\!\left[\big(m_s(x) - \hat{m}_{s, h_n}(x)\big)^2\right] &\le A_{0,s}^2 h_n^{2\beta_{1,s}} + \frac{A_{1,s} + A_{2,s}}{nh_n} \xrightarrow[n\to\infty]{} 0, \label{eq:mse_m_fija}\\
			\E\!\left[\big(f_s(x) - \hat{f}_{s, h_n^*}(x)\big)^2\right] &\le (A_{0,s}^*)^2 (h_n^*)^{2\beta_{2,s}} + \frac{A_{1,s}^* + C_{6,s}^*}{nh_n^*} \xrightarrow[n\to\infty]{} 0. \label{eq:mse_f_fija}
		\end{align}
		Substituting into Proposition~\ref{prop:transferencia}(i) yields $\E[(\hat{r}_{s, h_n/h_n^*}(x) - r_s(x))^2] \to 0$; convergence in probability follows from Markov's inequality.
	\end{proof}
	
	\begin{theorem}[Non-adaptive convergence rate]
		\label{thm:vel_noadapt}
		Under the assumptions of Corollary~\ref{cor:consistencia}, let $\beta_s = \beta_{1,s} \wedge \beta_{2,s}$, $\tilde{h}_s = n^{-1/(2\beta_{1,s}+1)}$, and $\tilde{h}_s^* = n^{-1/(2\beta_{2,s}+1)}$. For sufficiently large $n$, there exists $D_s > 0$ such that
		\[
		\E\!\left[\big(\hat{r}_{s, \tilde{h}_s/\tilde{h}_s^*}(x) - r_s(x)\big)^2\right] \le D_s\, n^{-\frac{2\beta_s}{2\beta_s+1}}.
		\]
	\end{theorem}
	
	\begin{proof}
		Since $\beta_{1,s}, \beta_{2,s} > 0$, we have $n\tilde{h}_s = n^{2\beta_{1,s}/(2\beta_{1,s}+1)} \gg (\log n)^8$, $\tilde{h}_s \ll (\log n)^{-2}$, $n\tilde{h}_s^* \gg e^{\sqrt{\log n}-1}$, and $\tilde{h}_s^* \ll e^{-\sqrt{\log n}}$, so $(\tilde{h}_s, \tilde{h}_s^*) \in [h_{\min}, h_{\max}] \times [h_{\min}^*, h_{\max}^*]$ for $n \ge n_0$. Evaluating \eqref{eq:mse_m_fija}--\eqref{eq:mse_f_fija} at $(\tilde{h}_s, \tilde{h}_s^*)$ and substituting into Proposition~\ref{prop:transferencia}(i), we obtain
		\[
		\E\!\left[\big(\hat{r}_{s, \tilde{h}_s/\tilde{h}_s^*}(x) - r_s(x)\big)^2\right] \le F_{1,s} C_{1,s} n^{-\frac{2\beta_{1,s}}{2\beta_{1,s}+1}} + F_{2,s} C_{2,s} n^{-\frac{2\beta_{2,s}}{2\beta_{2,s}+1}} + \frac{F_{3,s}}{n^4},
		\]
		with $C_{1,s} = A_{0,s}^2 + A_{1,s} + A_{2,s}$ and $C_{2,s} = (A_{0,s}^*)^2 + A_{1,s}^* + C_{6,s}^*$. Since $\beta \mapsto \frac{2\beta}{2\beta+1}$ is strictly increasing and strictly less than $1 < 4$, all powers are dominated by $n^{-2\beta_s/(2\beta_s+1)}$, concluding with $D_s = F_{1,s}C_{1,s} + F_{2,s}C_{2,s} + F_{3,s}$.
	\end{proof}
	
	%==============================================================================
	\section{Extension to the Latent-Regime (\emph{Markov-Switching}) Setting}
	\label{sec:latente}
	%==============================================================================
	
	When the chain $(S_i)_{i=1}^n$ is unobservable, the estimated weights $\hat{w}_{i,s}$ depend on the entire sample $\cD_n = \{(X_i, Y_i)\}_{i=1}^n$, breaking the term-by-term $\alpha$-mixing structure. To overcome this obstacle without imposing additional forgetting conditions on the hidden filter, we introduce the \textbf{bridge estimators with exact posterior weights} $w_{i,s} = \Prob(S_i = s \mid \cD_n)$:
	\[
	\hat{m}_{s, h}^{\mathrm{post}}(x) = \frac{1}{n}\sum_{i=1}^n K_h(x - X_i) Y_i w_{i,s}, \qquad
	\hat{f}_{s, h^*}^{\mathrm{post}}(x) = \frac{1}{n}\sum_{i=1}^n K_{h^*}(x - X_i) w_{i,s},
	\]
	and decompose $\hat{m}_{s, h}^{\mathrm{lat}} = \hat{m}_{s, h}^{\mathrm{post}} + \mathcal{E}_{s, h}$ and $\hat{f}_{s, h^*}^{\mathrm{lat}} = \hat{f}_{s, h^*}^{\mathrm{post}} + \mathcal{E}_{s, h^*}^*$, where
	\begin{align*}
		\mathcal{E}_{s, h}(x) &= \frac{1}{n}\sum_{i=1}^n K_h(x - X_i) Y_i \delta_{i,s}, &
		\mathcal{E}_{s, h, h'}(x) &= \frac{1}{n}\sum_{i=1}^n (K_h * K_{h'})(x - X_i) Y_i \delta_{i,s}, \\
		\mathcal{E}_{s, h^*}^*(x) &= \frac{1}{n}\sum_{i=1}^n K_{h^*}(x - X_i) \delta_{i,s}, &
		\mathcal{E}_{s, h^*, h'}^*(x) &= \frac{1}{n}\sum_{i=1}^n (K_{h^*} * K_{h'})(x - X_i) \delta_{i,s},
	\end{align*}
	with $\delta_{i,s} = \hat{w}_{i,s} - w_{i,s}$.
	
	\intuition{Why does the Rao--Blackwell \textit{"bridge"} work?}{Before turning to bounds on convex excesses, the conceptual key of Lemma~\ref{lem:rao_blackwell} lies in the fact that averaging over the full sample $\cD_n$ via the conditional projections $\hat{m}_{s,h}^{\mathrm{post}}(x) = \E[\hat{m}_{s,h}^{\mathrm{obs}}(x)\mid\cD_n]$ and $\hat{f}_{s,h^*}^{\mathrm{post}}(x) = \E[\hat{f}_{s,h^*}^{\mathrm{obs}}(x)\mid\cD_n]$ acts as a \textbf{variance damper}: it smooths out the uncertainty of not observing the latent state $S_i$ and mathematically guarantees that the bridge estimator never has a worse mean squared error than the observable estimator, while also inheriting the bounds on the Goldenshluger--Lepski convex excesses and the lower-deviation probabilities of the denominator without requiring restrictive exponential-forgetting assumptions on the hidden filter.}
	
	\begin{lemma}[Rao--Blackwell contraction for exact posterior weights]
		\label{lem:rao_blackwell}
		Under $(H_1)$--$(H_5)$, for every $h, h' \in \cH$ and $h^* \in \cH^*$:
		\begin{enumerate}[(i)]
			\item $\E[\hat{m}_{s, h}^{\mathrm{post}}(x)] = (K_h * m_s)(x)$, $\E[\hat{f}_{s, h^*}^{\mathrm{post}}(x)] = (K_{h^*} * f_s)(x)$, and
			\begin{align*}
				\E\big[(m_s(x) - \hat{m}_{s, h}^{\mathrm{post}}(x))^2\big] &\le \E\big[(m_s(x) - \hat{m}_{s, h}^{\mathrm{obs}}(x))^2\big], \\
				\E\big[(f_s(x) - \hat{f}_{s, h^*}^{\mathrm{post}}(x))^2\big] &\le \E\big[(f_s(x) - \hat{f}_{s, h^*}^{\mathrm{obs}}(x))^2\big].
			\end{align*}
			\item The excesses $T_{1,s}^{\mathrm{post}}, T_{2,s}^{\mathrm{post}}, T_{1,s}^{*,\mathrm{post}}, T_{2,s}^{*,\mathrm{post}}$ (defined analogously to the observable case) satisfy, for sufficiently large $n$:
			\begin{align*}
				\E\big[(T_{1,s}^{\mathrm{post}})^2\big] &\le A_{5,s}\frac{\log n}{n}, &
				\E\big[(T_{2,s}^{\mathrm{post}})^2\big] &\le A_{5,s}\norm{K}_1^2\frac{\log n}{n}, \\
				\E\big[(T_{1,s}^{*,\mathrm{post}})^2\big] &\le \frac{A_{5,s}^*}{n}, &
				\E\big[(T_{2,s}^{*,\mathrm{post}})^2\big] &\le \frac{A_{5,s}^*\norm{K}_1^2}{n}.
			\end{align*}
			\item If in addition $f_s \in \Sigma(\beta_{2,s}, L_{2,s})$ with $0 < \beta_{2,s} \le m_0$ and $L_{2,s} > 0$, there exists $\tilde{B}_{11,s} > 0$ such that for every $h^* \in [h_{\min}^*, h_{\max}^*]$ and all $n \ge 3$:
			\[
			\Prob\!\left(\hat{f}_{s, h^*}^{\mathrm{post}}(x) < \frac{3f_{\inf, s}}{4}\right) \le \tilde{B}_{11,s} n^{-13}.
			\]
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		Since $K_h(x - X_i)Y_i$ and $K_{h^*}(x - X_i)$ are $\cD_n$-measurable, we have the exact conditional-projection identities $\hat{m}_{s, h}^{\mathrm{post}}(x) = \E[\hat{m}_{s, h}^{\mathrm{obs}}(x) \mid \cD_n]$, $\hat{m}_{s, h, h'}^{\mathrm{post}}(x) = \E[\hat{m}_{s, h, h'}^{\mathrm{obs}}(x) \mid \cD_n]$, and $\hat{f}_{s, h^*}^{\mathrm{post}}(x) = \E[\hat{f}_{s, h^*}^{\mathrm{obs}}(x) \mid \cD_n]$.
		
		Parts (i) and (ii) follow from the law of iterated expectations and conditional Jensen's inequality applied, respectively, to the convex functions $z \mapsto (m_s(x) - z)^2$ and $\varphi_V(z) = (\max(\abs{z} - V, 0))^2$ ($V \ge 0$), combined with the bounds over $\cH$ and $\cH^*$ proved in Theorem~\ref{thm:oraculo_m} and Proposition~\ref{prop:oraculo_f}.
		
		For (iii), let $h^* \in [h_{\min}^*, h_{\max}^*]$. Writing $S_{n,s}^{*,\mathrm{post}} = \hat{f}_{s, h^*}^{\mathrm{post}}(x) - \E[\hat{f}_{s, h^*}^{\mathrm{post}}(x)]$ and $b_s(x) = \E[\hat{f}_{s, h^*}^{\mathrm{obs}}(x)] - f_s(x)$, there exists $n_1 \ge 3$ such that $\abs{b_s(x)} < f_{\inf, s}/8$ for all $n \ge n_1$, whence $\{\hat{f}_{s, h^*}^{\mathrm{post}}(x) < \frac{3}{4}f_{\inf, s}\} \subseteq \{-S_{n,s}^{*,\mathrm{post}} > c\}$ with $c = f_{\inf, s}/8$. Set $W = -S_{n,s}^{*,\mathrm{obs}}$, so that $-S_{n,s}^{*,\mathrm{post}} = \E[W \mid \cD_n]$. Pointwise we have $W \le \frac{c}{2} + W\1_{\{W > c/2\}}$; taking conditional expectation given $\cD_n$, applying Markov's inequality, and using $\abs{W} \le 2\norm{K}_\infty / h_{\min}^* \le 2\norm{K}_\infty n$ ($n \ge 3$):
		\begin{align*}
			\Prob\big(\E[W \mid \cD_n] > c\big)
			&\le \Prob\!\left(\E\big[W\1_{\{W > c/2\}} \mid \cD_n\big] > \frac{c}{2}\right) \\
			&\le \frac{2}{c}\E\big[W\1_{\{W > c/2\}}\big] \le \frac{32\norm{K}_\infty}{f_{\inf, s}}\,n\,\Prob\!\left(W > \frac{f_{\inf, s}}{16}\right).
		\end{align*}
		Evaluating \eqref{eq:bernstein_f} at $t_0 = 28\log n$ (for which $\lambda_s^*(28\log n) < f_{\inf, s}/16$ for all $n \ge n_2 \ge n_1$) yields $\Prob(W > f_{\inf, s}/16) \le n^{-14}$, concluding (iii) after adjusting $\tilde{B}_{11,s}$ to cover $3 \le n < n_2$.
	\end{proof}
	
	\begin{lemma}[Uniform control of the perturbation from weight estimation]
		\label{lem:perturbacion}
		Under $(H_1)$--$(H_6)$, there exist positive constants $C_M, \tilde{C}_w, C_M^*$ (independent of $n$, $h$, and $h^*$) such that for all $n \ge 3$, every $h \in \cH$, and every $h^* \in \cH^*$:
		\begin{enumerate}[(i)]
			\item $\norm{\max_{h' \in \cH} \abs{\mathcal{E}_{s, h'}(x)}}_{L_2} \le C_M \varepsilon_n + \frac{\sqrt{\tilde{C}_w}}{n^2}$ and $\norm{\max_{h' \in \cH} \abs{\mathcal{E}_{s, h, h'}(x)}}_{L_2} \le C_M \norm{K}_1 \varepsilon_n + \frac{\sqrt{\tilde{C}_w}\norm{K}_1}{n^2}$;
			\item $\norm{\max_{h' \in \cH^*} \abs{\mathcal{E}_{s, h'}^*(x)}}_{L_2} \le C_M^* \varepsilon_n + \frac{\norm{K}_\infty\sqrt{C_w}}{n^5}$ and $\norm{\max_{h' \in \cH^*} \abs{\mathcal{E}_{s, h^*, h'}^*(x)}}_{L_2} \le C_M^* \norm{K}_1 \varepsilon_n + \frac{\norm{K}_\infty\norm{K}_1\sqrt{C_w}}{n^5}$.
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		Let $M_{h'} = \frac{1}{n}\sum_{i=1}^n \abs{K_{h'}(x - X_i)}\abs{Y_i}$. On $\cG_n$, we have $\abs{\delta_{i,s}} \le \varepsilon_n$, and therefore
		\[
		\max_{h' \in \cH}\abs{\mathcal{E}_{s, h'}(x)}^2\1_{\cG_n} \le \varepsilon_n^2 \max_{h' \in \cH} M_{h'}^2.
		\]
		For $X_i \in B(x)$, we bound
		\[
		\abs{Y_i} \le r_{\sup} + \sigma_{\max}\abs{\xi_i} = c_0 + \sigma_{\max}\zeta_i, \qquad c_0 = r_{\sup} + \sigma_{\max}\sqrt{2/\pi}, \quad \zeta_i = \abs{\xi_i} - \sqrt{2/\pi},
		\]
		where $(\zeta_i)$ is i.i.d., centered, with variance $1 - 2/\pi < 1$, and independent of $\mathbb{W}$. Thus, $0 \le M_{h'} \le c_0 M_{h'}^{(1)} + \sigma_{\max} N_{h'}$, with $M_{h'}^{(1)} = \frac{1}{n}\sum_{i=1}^n \abs{K_{h'}(x - X_i)}$ and $N_{h'} = \frac{1}{n}\sum_{i=1}^n \abs{K_{h'}(x - X_i)}\zeta_i$. Hence,
		\[
		M_{h'}^2 \le 4c_0^2\big(\E[M_{h'}^{(1)}]\big)^2 + 4c_0^2\big(M_{h'}^{(1)} - \E[M_{h'}^{(1)}]\big)^2 + 2\sigma_{\max}^2 N_{h'}^2.
		\]
		Uniformly in $h'$, $\E[M_{h'}^{(1)}] \le g_{\sup}\norm{K}_1$, $\Var(M_{h'}^{(1)}) \le C^{(1)}/(nh')$ (by the argument of Proposition~\ref{prop:varianza_m}), and $\E[N_{h'}^2] \le g_{\sup}\norm{K}_2^2/(nh')$. Replacing the maximum over $\cH$ by the sum and using $\sum_{h' \in \cH} (nh')^{-1} \le \frac{e}{(e-1)(\log n)^8} \le \frac{e}{e-1}$ ($n \ge 3$), there exists $C_M > 0$ such that $\E[\max_{h' \in \cH} M_{h'}^2] \le C_M^2$.
		
		On $\cG_n^c$, using $\abs{\delta_{i,s}} \le 1$, $h' \ge h_{\min}$, Cauchy--Schwarz, Jensen, $\mu_4 = 8(r_{\sup}^4 + 3\sigma_{\max}^4)$, and $(H_6)$:
		\[
		\E\!\left[\max_{h' \in \cH}\abs{\mathcal{E}_{s, h'}(x)}^2 \1_{\cG_n^c}\right] \le \frac{\norm{K}_\infty^2 \sqrt{\mu_4}}{h_{\min}^2}\big(\Prob(\cG_n^c)\big)^{1/2} \le \frac{\norm{K}_\infty^2\sqrt{\mu_4 C_w}}{(\log n)^{16}} n^{-4} \le \frac{\tilde{C}_w}{n^4}.
		\]
		Adding the parts on $\cG_n$ and $\cG_n^c$ and taking square roots yields the first bound of (i); the second follows from $\norm{K_h * K_{h'}}_p \le \norm{K_{h'}}_p\norm{K}_1$. For (ii), the same scheme with $M_{h'}^{(1)}$ over $\cH^*$ (where $\sum_{h'\in\cH^*}(nh')^{-1} \le 2$) and $\abs{\mathcal{E}_{s, h'}^*(x)} \le \norm{K}_\infty n$ on $\cG_n^c$ produces $\E[\max_{h'\in\cH^*}\abs{\mathcal{E}_{s, h'}^*(x)}^2] \le (C_M^*)^2 \varepsilon_n^2 + \norm{K}_\infty^2 C_w n^{-10}$.
	\end{proof}
	
	\begin{proposition}[Ratio control, consistency, and non-adaptive rate in the latent regime]
		\label{prop:cociente_latente}
		Under $(H_1)$--$(H_6)$ and $f_s \in \Sigma(\beta_{2,s}, L_{2,s})$ with $0 < \beta_{2,s} \le m_0$, $L_{2,s} > 0$:
		\begin{enumerate}[(i)]
			\item There exists $F_{3,s}^{\mathrm{lat}} > 0$ such that, for sufficiently large $n$ and every pair $(h, h^*) \in [h_{\min}, h_{\max}] \times [h_{\min}^*, h_{\max}^*]$ (as well as for $(\hat{h}_s^{\mathrm{lat}}, \hat{h}_s^{*,\mathrm{lat}}) \in \cH \times \cH^*$):
			\[
			\E\!\left[\big(r_s(x) - \hat{r}_{s, h/h^*}^{\mathrm{lat}}(x)\big)^2\right] \le F_{1,s}\E\!\left[\big(m_s(x) - \hat{m}_{s, h}^{\mathrm{lat}}(x)\big)^2\right] + F_{2,s}\E\!\left[\big(f_s(x) - \hat{f}_{s, h^*}^{\mathrm{lat}}(x)\big)^2\right] + \frac{F_{3,s}^{\mathrm{lat}}}{n^4}.
			\]
			\item If in addition $m_s \in \Sigma(\beta_{1,s}, L_{1,s})$ with $0 < \beta_{1,s} \le m_0$, then for every sequence $(h_n, h_n^*) \in [h_{\min}, h_{\max}] \times [h_{\min}^*, h_{\max}^*]$ it holds that $\hat{r}_{s, h_n/h_n^*}^{\mathrm{lat}}(x) \xrightarrow{L_2, \Prob} r_s(x)$; and at the optimal bandwidths $(\tilde{h}_s, \tilde{h}_s^*)$ of Theorem~\ref{thm:vel_noadapt} there exist $D_s^{\mathrm{lat}}, D_w > 0$ such that
			\[
			\E\!\left[\big(\hat{r}_{s, \tilde{h}_s/\tilde{h}_s^*}^{\mathrm{lat}}(x) - r_s(x)\big)^2\right] \le D_s^{\mathrm{lat}} n^{-\frac{2\beta_s}{2\beta_s+1}} + D_w \varepsilon_n^2.
			\]
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		For (i), consider $\Omega_{s, \tilde{h}^*}^{\mathrm{lat}} = \{\hat{f}_{s, \tilde{h}^*}^{\mathrm{lat}}(x) \ge f_{\inf, s}/2\}$. Since $\hat{f}_{s, h^*}^{\mathrm{lat}}(x) \ge \hat{f}_{s, h^*}^{\mathrm{post}}(x) - \abs{\mathcal{E}_{s, h^*}^*(x)}$ and on $\cG_n$ we have $\abs{\mathcal{E}_{s, h^*}^*(x)} \le \varepsilon_n M_{h^*}^{(1)}$, taking $n$ large enough that $\varepsilon_n g_{\sup}\norm{K}_1 < f_{\inf, s}/8$:
		\[
		\big(\Omega_{s, \hat{h}_s^{*,\mathrm{lat}}}^{\mathrm{lat}}\big)^c \subseteq \cG_n^c \;\cup\; \bigcup_{h^* \in \cH^*}\left\{\hat{f}_{s, h^*}^{\mathrm{post}}(x) < \frac{3f_{\inf, s}}{4}\right\} \;\cup\; \bigcup_{h^* \in \cH^*}\left\{M_{h^*}^{(1)} - \E[M_{h^*}^{(1)}] > \frac{f_{\inf, s}}{8}\right\}
		\]
		(and without the union over $\cH^*$ in the fixed-$h^*$ case). By $(H_6)$, Lemma~\ref{lem:rao_blackwell}(iii), the Bernstein inequality \eqref{eq:bernstein_f} applied to $M_{h^*}^{(1)}$ at $t_0 = 26\log n$, and $\abs{\cH^*} \le n$, we obtain $\Prob((\Omega_{s, \tilde{h}^*}^{\mathrm{lat}})^c) \le B_{11,s}^{\mathrm{lat}} n^{-12}$. Since $0 \le \hat{w}_{i,s} \le 1$, the argument of Proposition~\ref{prop:transferencia} (using the unconditional fourth moment $\E[Y_i^4] \le \mu_4$) proves (i).
		
		For (ii), using $\hat{m}_{s, h_n}^{\mathrm{lat}} = \hat{m}_{s, h_n}^{\mathrm{post}} + \mathcal{E}_{s, h_n}$, Lemma~\ref{lem:rao_blackwell}(i), and Lemma~\ref{lem:perturbacion} (at a fixed point):
		\begin{align*}
			\E\big[(m_s(x) - \hat{m}_{s, h_n}^{\mathrm{lat}}(x))^2\big] &\le 2\E\big[(m_s(x) - \hat{m}_{s, h_n}^{\mathrm{obs}}(x))^2\big] + 2c_M^2\varepsilon_n^2 + \frac{2\tilde{c}_w}{n^4}, \\
			\E\big[(f_s(x) - \hat{f}_{s, h_n^*}^{\mathrm{lat}}(x))^2\big] &\le 2\E\big[(f_s(x) - \hat{f}_{s, h_n^*}^{\mathrm{obs}}(x))^2\big] + 2(c_M^*)^2\varepsilon_n^2 + \frac{2\norm{K}_\infty^2 C_w}{n^{10}}.
		\end{align*}
		Substituting into (i) and applying Corollary~\ref{cor:consistencia} and Theorem~\ref{thm:vel_noadapt} yields (ii).
	\end{proof}
	
	\begin{theorem}[Oracle inequalities in the latent-regime setting]
		\label{thm:oraculo_latente}
		Under $(H_1)$--$(H_6)$, for sufficiently large $n$:
		\begin{enumerate}[(i)]
			\item $\norm{m_s(x) - \hat{m}_{s, \hat{h}_s^{\mathrm{lat}}}^{\mathrm{lat}}(x)}_{L_2} \le \min_{h \in \cH}\!\left(A_{6,s} C_s(h) + A_{7,s}(1 + \delta_n)\frac{(\log n)^{1/2}}{(nh)^{1/2}}\right) + A_{8,s}^{\mathrm{lat}}\frac{(\log n)^{1/2}}{n^{1/2}} + C_{9,s}\varepsilon_n$.
			\item $\norm{f_s(x) - \hat{f}_{s, \hat{h}_s^{*,\mathrm{lat}}}^{\mathrm{lat}}(x)}_{L_2} \le \min_{h^* \in \cH^*}\!\left(A_{6,s}^* C_s^*(h^*) + A_{7,s}^*(1 + \delta_n^*)\frac{(\log n)^{1/2}}{(nh^*)^{1/2}}\right) + \frac{A_{8,s}^{*,\mathrm{lat}}}{n^{1/2}} + C_{9,s}^*\varepsilon_n$.
			\item If in addition $f_s \in \Sigma(\beta_{2,s}, L_{2,s})$ with $0 < \beta_{2,s} \le m_0$ and $L_{2,s} > 0$, then
			\begin{align*}
				\norm{r_s(x) - \hat{r}_{s, \hat{h}_s^{\mathrm{lat}}/\hat{h}_s^{*,\mathrm{lat}}}^{\mathrm{lat}}(x)}_{L_2}
				&\le \sqrt{F_{1,s}}\min_{h \in \cH}\!\left(A_{6,s} C_s(h) + A_{7,s}(1 + \delta_n)\frac{(\log n)^{1/2}}{(nh)^{1/2}}\right) \\
				&\quad + \sqrt{F_{2,s}}\min_{h^* \in \cH^*}\!\left(A_{6,s}^* C_s^*(h^*) + A_{7,s}^*(1 + \delta_n^*)\frac{(\log n)^{1/2}}{(nh^*)^{1/2}}\right) \\
				&\quad + R_s^{\mathrm{lat}}\frac{(\log n)^{1/2}}{n^{1/2}} + C_{10,s}\varepsilon_n,
			\end{align*}
			where $C_{9,s} = (3 + 2\norm{K}_1)C_M$, $C_{9,s}^* = (3 + 2\norm{K}_1)C_M^*$, and $C_{10,s} = \sqrt{F_{1,s}} C_{9,s} + \sqrt{F_{2,s}} C_{9,s}^*$.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		For (i), fixing $h \in \cH$, the triangle inequality and the minimality of $\hat{h}_s^{\mathrm{lat}}$ give
		\[
		\abs{m_s(x) - \hat{m}_{s, \hat{h}_s^{\mathrm{lat}}}^{\mathrm{lat}}(x)} \le \abs{m_s(x) - \hat{m}_{s, h}^{\mathrm{lat}}(x)} + 2\big(A_s^{\mathrm{lat}}(h, x) + V_s(h)\big).
		\]
		Substituting $\hat{m}^{\mathrm{lat}} = \hat{m}^{\mathrm{post}} + \mathcal{E}$ and applying $\{a + b + c\}_+ \le \{a\}_+ + b + c$ ($b, c \ge 0$), for every $h' \in \cH$:
		\begin{align*}
			\big\{\abs{\hat{m}_{s, h, h'}^{\mathrm{lat}}(x) - \hat{m}_{s, h'}^{\mathrm{lat}}(x)} - V_s(h')\big\}_+
			&\le \big\{\abs{\hat{m}_{s, h'}^{\mathrm{post}}(x) - \E\hat{m}_{s, h'}^{\mathrm{post}}(x)} - V_{1,s}(h')\big\}_+ \\
			&\quad + \big\{\abs{\hat{m}_{s, h, h'}^{\mathrm{post}}(x) - \E\hat{m}_{s, h, h'}^{\mathrm{post}}(x)} - V_{2,s}(h')\big\}_+ \\
			&\quad + \norm{K}_1 C_s(h) + \abs{\mathcal{E}_{s, h'}(x)} + \abs{\mathcal{E}_{s, h, h'}(x)}.
		\end{align*}
		Taking the maximum over $h' \in \cH$, using
		\[
		\abs{m_s(x) - \hat{m}_{s, h}^{\mathrm{lat}}(x)} \le \abs{m_s(x) - \hat{m}_{s, h}^{\mathrm{post}}(x)} + \max_{h'\in\cH}\abs{\mathcal{E}_{s, h'}(x)},
		\]
		and passing to the $L_2$ norm:
		\begin{align*}
			\norm{m_s(x) - \hat{m}_{s, \hat{h}_s^{\mathrm{lat}}}^{\mathrm{lat}}(x)}_{L_2}
			&\le \norm{m_s(x) - \hat{m}_{s, h}^{\mathrm{post}}(x)}_{L_2} + 2\norm{T_{1,s}^{\mathrm{post}}}_{L_2} + 2\norm{T_{2,s}^{\mathrm{post}}}_{L_2} \\
			&\quad + 2\norm{K}_1 C_s(h) + 2V_s(h) + 3\norm{\max_{h'\in\cH}\abs{\mathcal{E}_{s, h'}(x)}}_{L_2} + 2\norm{\max_{h'\in\cH}\abs{\mathcal{E}_{s, h, h'}(x)}}_{L_2}.
		\end{align*}
		Applying Lemma~\ref{lem:rao_blackwell}(i)--(ii), Proposition~\ref{prop:varianza_m}, and Lemma~\ref{lem:perturbacion}(i), absorbing the $O(n^{-2})$ remainder into $A_{8,s}^{\mathrm{lat}}(\log n/n)^{1/2}$, and taking the minimum over $h \in \cH$ yields (i). The proof of (ii) is analogous over $\cH^*$ using Lemma~\ref{lem:perturbacion}(ii). Finally, (iii) follows by taking square roots in Proposition~\ref{prop:cociente_latente}(i) and substituting (i) and (ii).
	\end{proof}
	
	%==============================================================================
	\section{Fully Data-Driven Penalty}
	\label{sec:datadriven}
	%==============================================================================
	
	To eliminate all dependence on unknown constants in the penalties, we define in the observable regime $s \in \cE$ the empirical local variance estimators:
	\[
	\widehat{J}_s(h) = \frac{1}{n^2}\sum_{i=1}^n K_h^2(x - X_i) Y_i^2 \1_{\{S_i = s\}}, \qquad
	\widehat{J}_s^*(h^*) = \frac{1}{n^2}\sum_{i=1}^n K_{h^*}^2(x - X_i) \1_{\{S_i = s\}},
	\]
	whose exact expectations are $J_s(h) = \frac{1}{n}\int_{\R} K_h^2(x - t)(r_s(t)^2 + \sigma_s^2)f_s(t)\,dt$ and $J_s^*(h^*) = \frac{1}{n}\int_{\R} K_{h^*}^2(x - t)f_s(t)\,dt$. With $\gamma > 2$, $\gamma^* > 2$, $\delta_n = (\log n)^{-1/5}$, and $\delta_n^* = (\log n)^{-1/2}$, we introduce the random penalties
	\[
	\widehat{V}_s(h) = \sqrt{2\gamma\!\left(\widehat{J}_s(h) + \frac{\delta_n}{nh}\right)\log n}\,(1 + \delta_n), \qquad
	\widehat{V}_s^*(h^*) = \sqrt{2\gamma^*\!\left(\widehat{J}_s^*(h^*) + \frac{\delta_n^*}{nh^*}\right)\log n}\,(1 + \delta_n^*),
	\]
	and the maximum-bandwidth selection rules $h \vee h' = \max\{h, h'\}$:
	\begin{equation}
		\widehat{h}_s^{\mathrm{dd}} = \argmin_{h \in \cH}\big\{\widehat{A}_s(h, x) + \widehat{V}_s(h)\big\}, \qquad
		\widehat{h}_s^{*,\mathrm{dd}} = \argmin_{h^* \in \cH^*}\big\{\widehat{A}_s^*(h^*, x) + \widehat{V}_s^*(h^*)\big\},
		\label{eq:GL_dd}
	\end{equation}
	where
	\begin{align*}
		\widehat{A}_s(h, x) &= \max_{h' \in \cH}\Big\{\abs{\hat{m}_{s, h \vee h'}(x) - \hat{m}_{s, h'}(x)} - \widehat{V}_s(h') - \widehat{V}_s(h \vee h')\Big\}_+, \\
		\widehat{A}_s^*(h^*, x) &= \max_{h' \in \cH^*}\Big\{\abs{\hat{f}_{s, h^* \vee h'}(x) - \hat{f}_{s, h'}(x)} - \widehat{V}_s^*(h') - \widehat{V}_s^*(h^* \vee h')\Big\}_+.
	\end{align*}
	
	\intuition{Empirical balance and fractional $(3/4, 1/4)$ weights}{This fully data-driven version preserves intact the \textbf{two-pan balance} logic of Goldenshluger--Lepski, while replacing unknown population constants by the empirical local variance estimators $\widehat{J}_s(h)$ and $\widehat{J}_s^*(h^*)$ together with the maximum-bandwidth rule $h \vee h' = \max\{h, h'\}$. To ensure that these empirical variances over the squared kernel $\widetilde{K} = K^2$ concentrate uniformly with probability $1 - O(n^{-12})$ even under unbounded Gaussian errors, the proof of Lemma~\ref{lem:conc_J} applies a second covariance interpolation with weights $(3/4, 1/4)$: just like the $(2/3, 1/3)$ weights of Section~\ref{sec:tecnicos}, these exponents \textbf{balance two opposing effects}, compensating for the loss of independence at short lags against exponential decay at long lags under the quadratic scaling of the data.}
	
	\begin{lemma}[Uniform concentration of $\widehat{J}_s(h)$ and $\widehat{J}_s^*(h^*)$]
		\label{lem:conc_J}
		Under $(H_1)$--$(H_5)$, there exist positive constants $C_J$ and $C_J^*$ such that, for the events
		\[
		\mathcal{E}_n = \bigcap_{h \in \cH}\left\{\abs{\widehat{J}_s(h) - J_s(h)} \le \frac{\delta_n}{2nh}\right\}, \qquad
		\mathcal{E}_n^* = \bigcap_{h^* \in \cH^*}\left\{\abs{\widehat{J}_s^*(h^*) - J_s^*(h^*)} \le \frac{\delta_n^*}{2nh^*}\right\},
		\]
		we have $\Prob(\mathcal{E}_n^c) \le C_J n^{-12}$ and $\Prob((\mathcal{E}_n^*)^c) \le C_J^* n^{-12}$ for all $n \ge 3$.
	\end{lemma}
	
	\begin{proof}
		Define the squared kernel $\widetilde{K}(u) = K^2(u)$ and $\widetilde{K}_h(z) = h^{-1}\widetilde{K}(z/h) = h K_h^2(z)$. By $(H_5)$, $\operatorname{supp}(\widetilde{K}) \subseteq [-1, 1]$ and $\norm{\widetilde{K}}_\infty = \norm{K}_\infty^2$, $\norm{\widetilde{K}}_1 = \norm{K}_2^2$, $\norm{\widetilde{K}}_2 = \norm{K}_4^2$ are finite. Moreover,
		\[
		nh\,\widehat{J}_s(h) = \frac{1}{n}\sum_{i=1}^n \widetilde{K}_h(x - X_i) Y_i^2 \1_{\{S_i = s\}}, \qquad
		nh^*\,\widehat{J}_s^*(h^*) = \frac{1}{n}\sum_{i=1}^n \widetilde{K}_{h^*}(x - X_i)\1_{\{S_i = s\}}.
		\]
		
		\emph{Bounded case ($\widehat{J}_s^*$).} For $h^* \in \cH^*$, the centered sum $\widetilde{S}_{n,s}^*(h^*) = nh^*(\widehat{J}_s^*(h^*) - J_s^*(h^*))$ has the same structure as $S_{n,s}^*$ in Proposition~\ref{prop:oraculo_f} with $\widetilde{K}$ in place of $K$. By \eqref{eq:bernstein_f}, $\Prob(\abs{\widetilde{S}_{n,s}^*(h^*)} \ge \widetilde{\lambda}_s^*(u)) \le 2e^{-u/2}$. Evaluating at $t_0 = 26\log n$ and using $nh^* \ge e^{\sqrt{\log n}-1}$, we have $\widetilde{\lambda}_s^*(t_0) = O\big((\log n)^3 e^{-\frac{1}{2}\sqrt{\log n}}\big) = o(\delta_n^*)$, hence $\widetilde{\lambda}_s^*(t_0) \le \delta_n^*/2$ for $n \ge n_1^*$. A union bound over $\abs{\cH^*} \le n$ gives $\Prob((\mathcal{E}_n^*)^c) \le 2n^{-12}$ ($n \ge n_1^*$), concluding with $C_J^* = \max\{2, (n_1^*)^{12}\}$.
		
		\emph{Unbounded case ($\widehat{J}_s$).} Consider the sample event $\cM_{n,s} = \bigcap_{i=1}^n \{S_i = s \Rightarrow \abs{Y_i} \le M_{n,s}\}$ and the truncated estimator $\widetilde{J}_s(h) = \frac{1}{n^2}\sum_{i=1}^n K_h^2(x - X_i)Y_i^2\1_{\{S_i = s\}}\1_{\{\abs{Y_i} \le M_{n,s}\}}$. By the Gaussian tail bound, $\Prob(\cM_{n,s}^c) \le \frac{2n}{\sqrt{2\pi}\log n} e^{-(\log n)^2/2} \le n^{-12}$ for $n \ge n_1$. By Cauchy--Schwarz and $h \ge h_{\min} = (\log n)^8/n$, the truncation bias satisfies
		\[
		0 \le nh\big(J_s(h) - \E[\widetilde{J}_s(h)]\big) \le C_0\frac{n}{(\log n)^{17/2}} e^{-(\log n)^2/4} = o(\delta_n),
		\]
		so $nh(J_s(h) - \E[\widetilde{J}_s(h)]) \le \delta_n/4$ for all $n \ge n_2 \ge n_1$ and all $h \in \cH$. Since $\widehat{J}_s(h) = \widetilde{J}_s(h)$ on $\cM_{n,s}$, we have $\mathcal{E}_n^c \subseteq \cM_{n,s}^c \cup \bigcup_{h\in\cH}\{\abs{\widetilde{S}_{n,s}(h)} > \delta_n/4\}$, where $\widetilde{S}_{n,s}(h) = nh(\widetilde{J}_s(h) - \E[\widetilde{J}_s(h)]) = \sum_{i=1}^n \widetilde{Z}_{i,s}$.
		
		For $\widetilde{Z}_{i,s} = \widetilde{G}_s(W_i,\xi_i) - \E[\widetilde{G}_s(W_i,\xi_i)]$ with $\widetilde{G}_s(W_i,\xi_i) = \frac{1}{n}\widetilde{K}_h(x - X_i)Y_i^2\1_{\{S_i=s\}}\1_{\{\abs{Y_i}\le M_{n,s}\}}$, we have $\abs{\widetilde{Z}_{i,s}} \le \widetilde{D}_{1,s}(h) := \frac{2\norm{K}_\infty^2 M_{n,s}^2}{nh}$, while the direct and structural bounds (analogous to Proposition~\ref{prop:cov_productos}, using $M_{n,s}^4 \le (\sigma_s + r_{\sup,s})^4 h^{-2}$ since $h \le (\log n)^{-2}$) yield
		\[
		\widetilde{\gamma}_{s, h}(u, v) \le 7\widetilde{B}_{5,s}(\widetilde{D}_{1,s}(h))^{l-2}\frac{1}{n^2}, \qquad
		\widetilde{\gamma}_{s, h}(u, v) \le (\widetilde{D}_{1,s}(h))^{l-2}\frac{4\widetilde{B}_{6,s}^2(\sigma_s + r_{\sup,s})^4}{n^2 h^4} a^k.
		\]
		Interpolating with weights $(3/4, 1/4)$ recovers the optimal scaling $n^{-2}h^{-1}$:
		\[
		\widetilde{\gamma}_{s, h}(u, v) = (\widetilde{\gamma}_{s, h}(u, v))^{3/4}(\widetilde{\gamma}_{s, h}(u, v))^{1/4} \le uv\,(\widetilde{D}_{1,s}(h))^{u+v-2}\frac{\widetilde{B}_{7,s}}{n^2 h} a^{k/4}.
		\]
		Applying Proposition~\ref{prop:DN} with $\rho(k) = a^{k/4}$ (which satisfies $\sum_{k=0}^\infty (k+1)^r a^{k/4} \le \widetilde{L}_1\widetilde{L}_2^r r!$) and Corollary~\ref{cor:bernstein_lambda}, we obtain $\Prob(\abs{\widetilde{S}_{n,s}(h)} \ge \widetilde{\lambda}_s(u)) \le 2e^{-u/2}$ with $\widetilde{\cA}_{n,s}(h) = \frac{\widetilde{A}_{1,s}}{nh} + \widetilde{B}_{8,s}\frac{(\log n)^{-1/2}}{nh}$ and $\widetilde{\cB}_{n,s}(h) = \widetilde{B}_s \frac{M_{n,s}^2}{nh}$. At $t_0 = 26\log n$, since $nh \ge (\log n)^8$ and $M_{n,s}^2 = O((\log n)^2)$, we have $\widetilde{\lambda}_s(t_0) = O((\log n)^{-3}) \le \delta_n/4$ for all $n \ge n_3 \ge n_2$. Using $\abs{\cH} \le \lfloor \log n \rfloor + 1 \le n$, we conclude $\Prob(\mathcal{E}_n^c) \le 3n^{-12}$ for $n \ge n_3$, and it suffices to choose $C_J = \max\{3, n_3^{12}\}$.
	\end{proof}
	
	Define the cumulative biases
	\[
	\bar{B}_s(h) = \sup_{h' \in \cH,\, h' \le h}\abs{\E\hat{m}_{s, h'}(x) - m_s(x)}, \qquad
	\bar{B}_s^*(h^*) = \sup_{h' \in \cH^*,\, h' \le h^*}\abs{\E\hat{f}_{s, h'}(x) - f_s(x)}.
	\]
	
	\begin{theorem}[Data-driven oracle inequalities]
		\label{thm:oraculo_dd}
		Under $(H_1)$--$(H_5)$, there exist positive constants $A_{7,s}^{\mathrm{dd}}, A_{8,s}^{\mathrm{dd}}, A_{7,s}^{*,\mathrm{dd}}, A_{8,s}^{*,\mathrm{dd}}$ such that, for sufficiently large $n$:
		\begin{enumerate}[(i)]
			\item $\norm{m_s(x) - \hat{m}_{s, \widehat{h}_s^{\mathrm{dd}}}(x)}_{L_2} \le \min_{h \in \cH}\!\left(5\bar{B}_s(h) + A_{7,s}^{\mathrm{dd}}(1 + \delta_n)\frac{(\log n)^{1/2}}{(nh)^{1/2}}\right) + A_{8,s}^{\mathrm{dd}}\frac{(\log n)^{1/2}}{n^{1/2}}$;
			\item $\norm{f_s(x) - \hat{f}_{s, \widehat{h}_s^{*,\mathrm{dd}}}(x)}_{L_2} \le \min_{h^* \in \cH^*}\!\left(5\bar{B}_s^*(h^*) + A_{7,s}^{*,\mathrm{dd}}(1 + \delta_n^*)\frac{(\log n)^{1/2}}{(nh^*)^{1/2}}\right) + \frac{A_{8,s}^{*,\mathrm{dd}}}{n^{1/2}}$.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		For (i), let $h \in \cH$ be arbitrary and write $\hat{h} = \widehat{h}_s^{\mathrm{dd}}$. By the triangle inequality:
		\[
		\abs{m_s(x) - \hat{m}_{s, \hat{h}}(x)} \le \abs{m_s(x) - \hat{m}_{s, h}(x)} + \abs{\hat{m}_{s, h}(x) - \hat{m}_{s, h \vee \hat{h}}(x)} + \abs{\hat{m}_{s, \hat{h}}(x) - \hat{m}_{s, h \vee \hat{h}}(x)}.
		\]
		Analyzing the three possible cases ($h = \hat{h}$, $h < \hat{h}$, and $\hat{h} < h$) and using the definition of $\widehat{A}_s$ together with the minimality $\widehat{A}_s(\hat{h}, x) + \widehat{V}_s(\hat{h}) \le \widehat{A}_s(h, x) + \widehat{V}_s(h)$, we obtain in all cases
		\[
		\abs{m_s(x) - \hat{m}_{s, \hat{h}}(x)} \le \abs{m_s(x) - \hat{m}_{s, h}(x)} + 2\big(\widehat{A}_s(h, x) + \widehat{V}_s(h)\big).
		\]
		In $\widehat{A}_s(h, x)$, every $h' \ge h$ makes the difference $\abs{\hat{m}_{s, h\vee h'} - \hat{m}_{s, h'}}$ vanish. For $h' < h$ ($h \vee h' = h$), by the triangle inequality:
		\[
		\big\{\abs{\hat{m}_{s, h}(x) - \hat{m}_{s, h'}(x)} - \widehat{V}_s(h') - \widehat{V}_s(h)\big\}_+ \le 2\widehat{T}_{1,s} + 2\bar{B}_s(h),
		\]
		where $\widehat{T}_{1,s} = \max_{h'\in\cH}\{\abs{\hat{m}_{s, h'}(x) - \E\hat{m}_{s, h'}(x)} - \widehat{V}_s(h')\}_+$. Passing to the $L_2$ norm:
		\begin{equation}
			\norm{m_s(x) - \hat{m}_{s, \hat{h}}(x)}_{L_2} \le \norm{m_s(x) - \hat{m}_{s, h}(x)}_{L_2} + 4\bar{B}_s(h) + 2\norm{\widehat{V}_s(h)}_{L_2} + 4\norm{\widehat{T}_{1,s}}_{L_2}.
			\label{eq:L2_dd}
		\end{equation}
		Since $\widehat{V}_s(h)^2$ is linear in $\widehat{J}_s(h)$ and $\E[\widehat{J}_s(h)] = J_s(h) \le A_{1,s}/(nh)$, for $n \ge 3$ ($\delta_n \le 1$):
		\[
		\norm{\widehat{V}_s(h)}_{L_2} = \sqrt{2\gamma\!\left(J_s(h) + \frac{\delta_n}{nh}\right)\log n}\,(1 + \delta_n) \le \sqrt{2\gamma(A_{1,s} + 1)}\,(1 + \delta_n)\frac{(\log n)^{1/2}}{(nh)^{1/2}}.
		\]
		To bound $\E[\widehat{T}_{1,s}^2]$, we partition into $\mathcal{E}_n$ and $\mathcal{E}_n^c$. On $\mathcal{E}_n$, simultaneously for all $h' \in \cH$ we have
		\[
		\widehat{V}_s(h') \ge V_{1,s}^{\mathrm{loc}}(h') := \sqrt{2\gamma\!\left(J_s(h') + \frac{\delta_n}{2nh'}\right)\log n}\,(1 + \delta_n).
		\]
		Retaining the exact diagonal term $n\E[Z_{1,s}^2] \le J_s(h')$ in Proposition~\ref{prop:bernstein_S}, we have $\Var(S_{n,s}) \le \cA_{n,s}^{\mathrm{loc}}(h') := J_s(h') + B_{8,s}\frac{(\log n)^{-1/2}}{nh'}$, and under $(H_1)$ and $(H_5)$ it holds that $J_s(h') \ge \frac{c_{\inf,s}}{nh'}$ with $c_{\inf,s} = \sigma_s^2 f_{\inf,s}\norm{K}_2^2 > 0$. For $n$ such that $B_{8,s}(\log n)^{-1/2} \le \delta_n/2$, the argument of Lemma~\ref{lem:asintotico_s} verifies $s_s^{\mathrm{loc}}(\gamma\abs{\log h'}) \le V_{1,s}^{\mathrm{loc}}(h')$, and integrating the tails (as in Theorem~\ref{thm:oraculo_m}) yields $\E[\widehat{T}_{1,s}^2\1_{\mathcal{E}_n}] \le A_{5,s}^{\mathrm{loc}}\frac{\log n}{n}$. On $\mathcal{E}_n^c$, by Cauchy--Schwarz, Jensen, and Lemma~\ref{lem:conc_J} ($\Prob(\mathcal{E}_n^c) \le C_J n^{-12}$), $\E[\widehat{T}_{1,s}^2\1_{\mathcal{E}_n^c}] \le C' n^{-4}$. Combining both parts with \eqref{eq:L2_dd} and Proposition~\ref{prop:varianza_m}, and taking the minimum over $h \in \cH$, establishes (i). The proof of (ii) is identical over $\cH^*$ with $\mathcal{E}_n^*$, without truncation.
	\end{proof}
	
	\begin{corollary}[Data-driven oracle inequality for the ratio estimator]
		\label{cor:oraculo_cociente_dd}
		Under the assumptions of Proposition~\ref{prop:transferencia}, for sufficiently large $n$ the fully data-driven ratio estimator $\hat{r}_{s, \widehat{h}_s^{\mathrm{dd}}/\widehat{h}_s^{*,\mathrm{dd}}}(x)$ satisfies
		\begin{align*}
			\norm{r_s(x) - \hat{r}_{s, \widehat{h}_s^{\mathrm{dd}}/\widehat{h}_s^{*,\mathrm{dd}}}(x)}_{L_2}
			&\le \sqrt{F_{1,s}}\min_{h \in \cH}\!\left(5\bar{B}_s(h) + A_{7,s}^{\mathrm{dd}}(1 + \delta_n)\frac{(\log n)^{1/2}}{(nh)^{1/2}}\right) \\
			&\quad + \sqrt{F_{2,s}}\min_{h^* \in \cH^*}\!\left(5\bar{B}_s^*(h^*) + A_{7,s}^{*,\mathrm{dd}}(1 + \delta_n^*)\frac{(\log n)^{1/2}}{(nh^*)^{1/2}}\right) + R_s^{\mathrm{dd}}\frac{(\log n)^{1/2}}{n^{1/2}},
		\end{align*}
		where $R_s^{\mathrm{dd}} = \sqrt{F_{1,s}} A_{8,s}^{\mathrm{dd}} + \sqrt{F_{2,s}} A_{8,s}^{*,\mathrm{dd}} + \sqrt{F_{3,s}}$.
	\end{corollary}
	
	\begin{proof}
		Since $\widehat{h}_s^{\mathrm{dd}} \in \cH$ and $\widehat{h}_s^{*,\mathrm{dd}} \in \cH^*$ almost surely, Proposition~\ref{prop:transferencia}(ii) applies directly. Taking square roots, applying subadditivity, and substituting Theorem~\ref{thm:oraculo_dd}(i)--(ii) yields the corollary.
	\end{proof}
	
	\begin{remark}[Data-driven integration in the latent-regime setting]
		\label{rem:latente_dd}
		When $S_i$ is hidden and $\1_{\{S_i=s\}}$ is replaced by $\hat{w}_{i,s}$ in $\widehat{J}_s^{\mathrm{lat}}(h)$ and $\widehat{J}_s^{*,\mathrm{lat}}(h^*)$, the uniform concentration of Lemma~\ref{lem:conc_J} and the oracle inequalities of Theorem~\ref{thm:oraculo_dd} and Corollary~\ref{cor:oraculo_cociente_dd} are preserved (with the additive term $C_{10,s}\varepsilon_n$ from Theorem~\ref{thm:oraculo_latente}) provided that $(H_6)$ holds with $\varepsilon_n = o(\delta_n^*)$. Indeed, the bridge projection $\widehat{J}_s^{\mathrm{post}}(h) = \E[\widehat{J}_s^{\mathrm{obs}}(h) \mid \cD_n]$ preserves the expectation $J_s(h)$ and transfers the exponential concentration of Lemma~\ref{lem:conc_J} via the argument of Lemma~\ref{lem:rao_blackwell}(iii) (at $t_0 = 28\log n$), while on $\cG_n \cap \cM_{n,s}$ the perturbation $nh\abs{\widehat{J}_s^{\mathrm{lat}}(h) - \widehat{J}_s^{\mathrm{post}}(h)}$ is $O(\varepsilon_n) = o(\delta_n)$ with probability $1 - O(n^{-12})$.
	\end{remark}
	
	%==============================================================================
	\section{Pointwise Quasi-Minimax Adaptivity}
	\label{sec:adaptatividad}
	%==============================================================================
	
	We now unify the oracle inequalities from Sections~\ref{sec:observable}--\ref{sec:datadriven} to prove pointwise adaptivity of the ratio estimator across all settings.
	
	\begin{theorem}[Pointwise quasi-minimax adaptivity of $\hat{r}_s$]
		\label{thm:adaptatividad}
		Fix $s \in \cE$ and assume $(H_1)$--$(H_5)$. Let $0 < \beta_{1,s} \le m_0$, $L_{1,s} > 0$, $0 < \beta_{2,s} \le m_0$, $L_{2,s} > 0$, and define $\beta_s = \beta_{1,s} \wedge \beta_{2,s}$. If $m_s \in \Sigma(\beta_{1,s}, L_{1,s})$ and $f_s \in \Sigma(\beta_{2,s}, L_{2,s})$, then for sufficiently large $n$:
		\begin{enumerate}[(i)]
			\item \textbf{Observable regime with theoretical penalty:} There exists $C_s > 0$ such that
			\[
			\left(\E\!\left[\big(\hat{r}_{s, \hat{h}_s/\hat{h}_s^*}^{\mathrm{obs}}(x) - r_s(x)\big)^2\right]\right)^{1/2} \le C_s \left(\frac{n}{\log n}\right)^{-\frac{\beta_s}{2\beta_s+1}}.
			\]
			\item \textbf{Data-driven observable regime:} There exists $C_s^{\mathrm{dd}} > 0$ such that
			\[
			\left(\E\!\left[\big(\hat{r}_{s, \widehat{h}_s^{\mathrm{dd}}/\widehat{h}_s^{*,\mathrm{dd}}}^{\mathrm{obs}}(x) - r_s(x)\big)^2\right]\right)^{1/2} \le C_s^{\mathrm{dd}} \left(\frac{n}{\log n}\right)^{-\frac{\beta_s}{2\beta_s+1}}.
			\]
			\item \textbf{Latent regime (\emph{Markov-switching}):} If $(H_6)$ also holds (with $\varepsilon_n = o(\delta_n^*)$ in the \emph{data-driven} version), there exists $C_s^{\mathrm{lat}} > 0$ such that
			\[
			\left(\E\!\left[\big(\hat{r}_{s, \hat{h}_s^{\mathrm{lat}}/\hat{h}_s^{*,\mathrm{lat}}}^{\mathrm{lat}}(x) - r_s(x)\big)^2\right]\right)^{1/2} \le C_s^{\mathrm{lat}} \left(\frac{n}{\log n}\right)^{-\frac{\beta_s}{2\beta_s+1}} + C_{10,s}\varepsilon_n.
			\]
			In particular, if $\varepsilon_n \le c_w (\log n/n)^{1/2}$ for some constant $c_w > 0$, the latent estimator (both theoretical and \emph{data-driven}) is simultaneously adaptive over the entire scale $0 < \beta_{1,s}, \beta_{2,s} \le m_0$ at the rate $(n/\log n)^{-\beta_s/(2\beta_s+1)}$.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		Define the theoretical optimal bandwidths
		\[
		h_{\beta_{1,s}} = \left(\frac{\log n}{n}\right)^{\frac{1}{2\beta_{1,s}+1}}, \qquad
		h_{\beta_{2,s}}^* = \left(\frac{\log n}{n}\right)^{\frac{1}{2\beta_{2,s}+1}}.
		\]
		For $n \ge 3$, $\log n/n < 1$, so $h_{\beta_{1,s}} < 1$ and $h_{\beta_{2,s}}^* < 1$. Choose the nonnegative integers $i = \lfloor \log(1/h_{\beta_{1,s}}) \rfloor$ and $k = \lfloor \log_2(1/h_{\beta_{2,s}}^*) \rfloor$, and set $h_{i+1} = e^{-(i+1)}$ and $h_{k+1}^* = 2^{-(k+1)}$. By definition of the floor function:
		\begin{equation}
			\frac{h_{\beta_{1,s}}}{e} < h_{i+1} \le h_{\beta_{1,s}}, \qquad
			\frac{h_{\beta_{2,s}}^*}{2} < h_{k+1}^* \le h_{\beta_{2,s}}^*.
			\label{eq:encajonamiento}
		\end{equation}
		Since $\beta_{1,s}, \beta_{2,s} > 0$, the following four limits hold:
		\begin{align*}
			\frac{e\,h_{\min}}{h_{\beta_{1,s}}} &= e(\log n)^{8 - \frac{1}{2\beta_{1,s}+1}} n^{-\frac{2\beta_{1,s}}{2\beta_{1,s}+1}} \to 0, &
			\frac{h_{\beta_{1,s}}}{h_{\max}} &= (\log n)^{2 + \frac{1}{2\beta_{1,s}+1}} n^{-\frac{1}{2\beta_{1,s}+1}} \to 0, \\
			\frac{2\,h_{\min}^*}{h_{\beta_{2,s}}^*} &= 2e^{\sqrt{\log n}-1}(\log n)^{-\frac{1}{2\beta_{2,s}+1}} n^{-\frac{2\beta_{2,s}}{2\beta_{2,s}+1}} \to 0, &
			\frac{h_{\beta_{2,s}}^*}{h_{\max}^*} &= e^{\sqrt{\log n}}(\log n)^{\frac{1}{2\beta_{2,s}+1}} n^{-\frac{1}{2\beta_{2,s}+1}} \to 0.
		\end{align*}
		Therefore, there exists $n_1 \ge 3$ such that $h_{i+1} \in \cH$ and $h_{k+1}^* \in \cH^*$ for all $n \ge n_1$.
		
		By Proposition~\ref{prop:sesgo} and the upper bounds in \eqref{eq:encajonamiento}:
		\begin{align*}
			\max\big\{C_s(h_{i+1}),\, \bar{B}_s(h_{i+1})\big\} &\le A_{0,s} h_{i+1}^{\beta_{1,s}} \le A_{0,s} h_{\beta_{1,s}}^{\beta_{1,s}} = A_{0,s}\left(\frac{n}{\log n}\right)^{-\frac{\beta_{1,s}}{2\beta_{1,s}+1}}, \\
			\max\big\{C_s^*(h_{k+1}^*),\, \bar{B}_s^*(h_{k+1}^*)\big\} &\le A_{0,s}^* (h_{k+1}^*)^{\beta_{2,s}} \le A_{0,s}^* (h_{\beta_{2,s}}^*)^{\beta_{2,s}} = A_{0,s}^*\left(\frac{n}{\log n}\right)^{-\frac{\beta_{2,s}}{2\beta_{2,s}+1}}.
		\end{align*}
		On the other hand, the lower bounds in \eqref{eq:encajonamiento} imply:
		\begin{align*}
			\frac{(\log n)^{1/2}}{(n h_{i+1})^{1/2}} &< e^{1/2}\left(\frac{\log n}{n}\right)^{1/2} h_{\beta_{1,s}}^{-1/2} = e^{1/2}\left(\frac{n}{\log n}\right)^{-\frac{\beta_{1,s}}{2\beta_{1,s}+1}}, \\
			\frac{(\log n)^{1/2}}{(n h_{k+1}^*)^{1/2}} &< \sqrt{2}\left(\frac{\log n}{n}\right)^{1/2} (h_{\beta_{2,s}}^*)^{-1/2} = \sqrt{2}\left(\frac{n}{\log n}\right)^{-\frac{\beta_{2,s}}{2\beta_{2,s}+1}}.
		\end{align*}
		For $n \ge 3$, we have $1 + \delta_n < 2$, $1 + \delta_n^* < 2$, and, by strict monotonicity of $\varphi(\beta) = \frac{\beta}{2\beta+1} < \frac{1}{2}$ on $(0, \infty)$, all three quantities $(n/\log n)^{-\beta_{1,s}/(2\beta_{1,s}+1)}$, $(n/\log n)^{-\beta_{2,s}/(2\beta_{2,s}+1)}$, and $(\log n/n)^{1/2}$ are bounded above by $(n/\log n)^{-\beta_s/(2\beta_s+1)}$.
		
		Evaluating the minima in Theorem~\ref{thm:oraculo_cociente}, Corollary~\ref{cor:oraculo_cociente_dd}, and Theorem~\ref{thm:oraculo_latente}(iii) (together with Remark~\ref{rem:latente_dd}) at $(h, h^*) = (h_{i+1}, h_{k+1}^*)$ directly yields parts (i), (ii), and (iii) with constants
		\begin{align*}
			C_s &= \sqrt{F_{1,s}}\big(A_{6,s}A_{0,s} + 2e^{1/2}A_{7,s}\big) + \sqrt{F_{2,s}}\big(A_{6,s}^* A_{0,s}^* + 2\sqrt{2} A_{7,s}^*\big) + R_s, \\
			C_s^{\mathrm{dd}} &= \sqrt{F_{1,s}}\big(5A_{0,s} + 2e^{1/2}A_{7,s}^{\mathrm{dd}}\big) + \sqrt{F_{2,s}}\big(5A_{0,s}^* + 2\sqrt{2} A_{7,s}^{*,\mathrm{dd}}\big) + R_s^{\mathrm{dd}},
		\end{align*}
		and analogously $C_s^{\mathrm{lat}}$. Finally, if $\varepsilon_n \le c_w (\log n/n)^{1/2}$, then automatically $\varepsilon_n = o(\delta_n^*)$ and $\varepsilon_n < c_w (n/\log n)^{-\beta_s/(2\beta_s+1)}$ for all $\beta_s > 0$, so the term $C_{10,s}\varepsilon_n$ is absorbed into the multiplicative constant. Since none of the procedures depends on $(\beta_{1,s}, L_{1,s}, \beta_{2,s}, L_{2,s})$, pointwise quasi-minimax adaptivity is established.
	\end{proof}
	
	\takeaway{Interpretation of the main result}{The rate $(n/\log n)^{-\beta_s/(2\beta_s+1)}$ matches the pointwise minimax rate $n^{-\beta_s/(2\beta_s+1)}$ up to the classical logarithmic factor unavoidable in pointwise adaptive estimation. Moreover, the accuracy in each regime $s \in \cE$ is governed by the smaller of the two regularities $\beta_s = \beta_{1,s} \wedge \beta_{2,s}$, both in the observable setting and in the latent setting whenever the uniform weight error satisfies $\varepsilon_n = O((\log n/n)^{1/2})$.}
	
	%==============================================================================
	\section{Conclusions}
	\label{sec:conclusiones}
	%==============================================================================
	
	In this paper we have formally resolved the problem of pointwise adaptive nonparametric estimation in univariate regime-switching regression models under exponentially decaying $\alpha$-mixing weak dependence, providing a rigorous answer to the theoretical research direction posed in Padrino García's doctoral dissertation \cite{PadrinoTesis}.
	
	The results obtained highlight four main conclusions:
	\begin{enumerate}[1.]
		\item \textbf{Complete closure of oracle theory for the ratio model:} By formulating the joint process $\mathbb{W} = ((X_i, S_i))_{i\in\Z}$ and truncating the observations at $M_{n,s} = \sigma_s\log n + r_{\sup,s}$, we established all supporting technical lemmas and pointwise oracle inequalities for the numerator $\hat{m}_{s,\hat{h}_s}$, the denominator $\hat{f}_{s,\hat{h}_s^*}$, and the ratio estimator $\hat{r}_{s,\hat{h}_s/\hat{h}_s^*}$. Furthermore, formulating the transfer inequality on the continuous intervals $[h_{\min}, h_{\max}] \times [h_{\min}^*, h_{\max}^*]$ ensures rigor when simultaneously evaluating non-adaptive optimal bandwidths and adaptive bandwidths over geometric grids.
		\item \textbf{Structural extension to latent (\emph{Markov-switching}) regimes:} Introducing bridge estimators with exact posterior weights $w_{i,s} = \Prob(S_i = s \mid \cD_n)$ and the Rao--Blackwell contraction lemma makes it possible to transfer quadratic risk bounds, Goldenshluger--Lepski convex excesses, and denominator lower-deviation probabilities directly from the observable to the latent setting without requiring additional exponential-forgetting assumptions on the hidden filter. Under condition $(H_6)$, quasi-minimax adaptivity is preserved intact whenever $\varepsilon_n = O((\log n/n)^{1/2})$.
		\item \textbf{Elimination of unknown constants (\emph{data-driven}):} Replacing theoretical penalties with empirical local variance estimators $\widehat{J}_s(h)$ and $\widehat{J}_s^*(h^*)$ together with the $h \vee h'$ rule yields a fully implementable data-driven procedure. Its theoretical validation rests on a covariance interpolation with weights $(3/4, 1/4)$ over the squared kernel $\widetilde{K} = K^2$, guaranteeing uniform concentration with probability $1 - O(n^{-12})$ even under unbounded Gaussian errors.
		\item \textbf{Open avenues for future research:} Building on the framework established here, three natural directions emerge: (i) designing and analyzing concrete weight-estimation algorithms (such as nonparametric EM schemes or recursive filtering) that explicitly verify condition $(H_6)$ with $\varepsilon_n = O((\log n/n)^{1/2})$; (ii) relaxing the Gaussianity of the errors $\epsilon_i$ to sub-exponential distributions or distributions with finite moments of order $2p$; and (iii) conducting numerical simulation studies to evaluate the finite-sample performance of the \emph{data-driven} penalty in observable and hidden regime-switching settings, as well as extending the methodology to multivariate covariates and functional data.
	\end{enumerate}
	
	Table~\ref{tab:sintesis_intuitiva} condenses the conceptual intuition unifying the technical tools developed across each of the three studied settings.
	
	\begin{table}[!htbp]
		\centering
		\caption{Intuitive synthesis of the three analyzed settings.}
		\label{tab:sintesis_intuitiva}
		\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{4.4cm}X}
			\toprule
			\textbf{Setting} & \textbf{Main Tool} & \textbf{Intuition of the Technical Contribution} \\
			\midrule
			Observable (theoretical) & Truncation $M_{n,s}$, Bernstein, and $(2/3, 1/3)$ interpolation & Prevents a near-zero denominator from blowing up the error and controls both short and long lags under weak dependence. \\
			\addlinespace
			Latent regime (\emph{Markov-switching}) & Posterior weights $w_{i,s}$ and Rao--Blackwell contraction & Uses conditional projection as a variance damper without imposing restrictive assumptions on the hidden filter. \\
			\addlinespace
			Data-driven & Kernel $\widetilde{K} = K^2$, $(3/4, 1/4)$ interpolation, and $h \vee h'$ rule & Replaces unknown population constants with empirical variances while preserving uniform concentration. \\
			\bottomrule
		\end{tabularx}
	\end{table}
	
	%==============================================================================


\begin{thebibliography}{99}
		
		\bibitem{Baraud2000}
		Y.~Baraud.
		Model selection for regression on a fixed design.
		\emph{Probability Theory and Related Fields}, 117(4):467--493, 2000.
		
		\bibitem{Baraud2002}
		Y.~Baraud.
		Model selection for regression on a random design.
		\emph{ESAIM: Probability and Statistics}, 6:127--146, 2002.
		
		\bibitem{Baraud2001}
		Y.~Baraud, F.~Comte, and G.~Viennet.
		Model selection for (auto-)regression with dependent data.
		\emph{ESAIM: Probability and Statistics}, 5:33--49, 2001.
		
		\bibitem{Bertin2014}
		K.~Bertin and N.~Klutchnikoff.
		Adaptive estimation of a density function using beta kernels.
		\emph{ESAIM: Probability and Statistics}, 18:400--417, 2014.
		
		\bibitem{Bertin2017}
		K.~Bertin and N.~Klutchnikoff.
		Pointwise adaptive estimation of the marginal density of a weakly dependent process.
		\emph{Journal of Statistical Planning and Inference}, 187:115--129, 2017.
		
		\bibitem{Bertin2016}
		K.~Bertin, C.~Lacour, and V.~Rivoirard.
		Adaptive pointwise estimation of conditional density function.
		\emph{Annales de l'Institut Henri Poincaré, Probabilités et Statistiques}, 52(2):939--980, 2016.
		
		\bibitem{Bertin2020a}
		K.~Bertin, N.~Klutchnikoff, J.~R.~León, and C.~Prieur.
		Adaptive density estimation on bounded domains under mixing conditions.
		\emph{Electronic Journal of Statistics}, 14(1):2198--2237, 2020.
		
		\bibitem{Bertin2020b}
		K.~Bertin, N.~Klutchnikoff, F.~Panloup, and M.~Varvenne.
		Adaptive estimation of the stationary density of a stochastic differential equation driven by a fractional Brownian motion.
		\emph{Statistical Inference for Stochastic Processes}, 2020.
		
		\bibitem{Bosq2012}
		D.~Bosq.
		\emph{Nonparametric Statistics for Stochastic Processes: Estimation and Prediction}, volume 110.
		Springer Science \& Business Media, 2012.
		
		\bibitem{Buhlmann2002}
		P.~Bühlmann, P.~Doukhan, and P.~A.~Nze.
		Weak dependence beyond mixing and asymptotics for nonparametric regression.
		\emph{The Annals of Statistics}, 30(2):397--430, 2002.
		
		\bibitem{Dedecker2007}
		J.~Dedecker, P.~Doukhan, G.~Lang, J.~R.~León, S.~Louhichi, and C.~Prieur.
		\emph{Weak Dependence: With Examples and Applications}.
		Lecture Notes in Statistics, volume 190, Springer, 2007.
		
		\bibitem{Doukhan1994}
		P.~Doukhan.
		\emph{Mixing: Properties and Examples}.
		Lecture Notes in Statistics, volume 85, Springer, 1994.
		
		\bibitem{Doukhan1999}
		P.~Doukhan and S.~Louhichi.
		A new weak dependence condition and applications to moment inequalities.
		\emph{Stochastic Processes and their Applications}, 84(2):313--342, 1999.
		
		\bibitem{Doukhan2007}
		P.~Doukhan and M.~H.~Neumann.
		Probability and moment inequalities for sums of weakly dependent random variables, with applications.
		\emph{Stochastic Processes and their Applications}, 117(7):878--903, 2007.
		
		\bibitem{Fermin2017}
		L.~J.~Fermín, R.~Ríos, and L.~A.~Rodríguez.
		A Robbins--Monro algorithm for non-parametric estimation of NAR process with Markov switching: Consistency.
		\emph{Journal of Time Series Analysis}, 2017.
		
		\bibitem{Goldenshluger2011}
		A.~Goldenshluger and O.~Lepski.
		Bandwidth selection in kernel density estimation: oracle inequalities and adaptive minimax optimality.
		\emph{The Annals of Statistics}, 39(3):1608--1632, 2011.
		
		\bibitem{Goldenshluger2013}
		A.~Goldenshluger and O.~Lepski.
		General selection rule from a family of linear estimators.
		\emph{Theory of Probability and its Applications}, 57(2):209--226, 2013.
		
		\bibitem{Ibragimov1979}
		I.~A.~Ibragimov and R.~Z.~Khasminskii.
		\emph{Asymptotic Theory of Estimation}.
		Nauka, Moscow, 1979.
		
		\bibitem{Lepski2014}
		O.~Lepski and N.~Serdyukova.
		Adaptive estimation under single-index constraint in a regression model.
		\emph{The Annals of Statistics}, 42(1):1--28, 2014.
		
		\bibitem{Massart2007}
		P.~Massart.
		\emph{Concentration Inequalities and Model Selection}.
		Springer, 2007.
		
		\bibitem{Nadaraya1989}
		E.~A.~Nadaraya.
		\emph{Nonparametric Estimation of Probability Densities and Regression Curves}.
		Springer, 1989.
		
		\bibitem{Nguyen2014}
		N.~B.~Nguyen.
		\emph{Adaptation via des inégalités d'oracle dans le modèle de régression avec design aléatoire}.
		Doctoral dissertation, Aix-Marseille Université, 2014.
		
		\bibitem{PadrinoTesis}
		M.~A.~Padrino García.
		\emph{Métodos de Estimación Adaptativos en Modelos de Regresión}.
		Doctoral dissertation, Instituto de Estadística, Universidad de Valparaíso, Chile. Advisors: K.~Bertin and L.~Fermín.
		
		\bibitem{Stone1977}
		C.~J.~Stone.
		Consistent nonparametric regression.
		\emph{The Annals of Statistics}, 5(4):595--620, 1977.
		
		\bibitem{Tsybakov2009}
		A.~B.~Tsybakov.
		\emph{Introduction to Nonparametric Estimation}.
		Springer Series in Statistics, Springer, New York, 2009.
		
	\end{thebibliography}
\end{document}